\PassOptionsToPackage{unicode,bookmarksnumbered}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[11pt,a4paper]{amsart}
\usepackage[a4paper,textwidth=132mm,hmarginratio=1:1,top=27mm,bottom=30mm,headheight=14pt,headsep=8mm,
  footskip=11mm]{geometry}
\usepackage{amsmath,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{textcomp}
\usepackage{tgpagella}
\usepackage[scale=0.92]{tgheros}
\usepackage{tgcursor}
\usepackage{amssymb}
\usepackage{newpxmath}
\usepackage{bm}
\usepackage[protrusion=true,expansion=true]{microtype}
\SetExpansion
  [ name = ahm-uniform ]
  { encoding = T1, family = qpl }
  { }
\SetProtrusion
  [ name = ahm-palatino-default ]
  { encoding = T1, family = qpl }
  {
    A = {50,50}, D = {,50}, J = {50,}, K = {,50}, L = {,50}, O = {25,},
    T = {50,50}, V = {50,50}, W = {50,50}, X = {50,50}, Y = {50,50}, b = {,25},
    d = {25,30}, f = {,50}, g = {,100}, k = {,50}, p = {,50}, q = {50,},
    r = {,50}, t = {,50}, v = {75,50}, w = {50,50}, x = {50,50}, y = {50,70},
    1 = {100,50}, 2 = {25,50}, 4 = {50,}, 6 = {50,}, 9 = {25,}, \AE = {100,},
    \OE = {25,}, . = {,700}, {,} = {,500}, : = {,500}, ; = {,500}, ! = {,100},
    ? = {,200}, @ = {50,50}, ~ = {200,250}, & = {50,100}, \% = {100,100}, * = {200,200},
    + = {250,250}, ( = {100,}, ) = {,300}, / = {200,300}, - = {400,500}, \textendash = {300,300},
    \textemdash = {200,200}, \textquoteleft = {500,700}, \textquoteright = {500,700}, \textquotedblleft = {300,400}, \textquotedblright = {300,400}, \textbackslash = {200,300},
    \quotesinglbase = {400,400}, \quotedblbase = {400,400}, \guilsinglleft = {400,400}, \guilsinglright = {300,500}, \guillemotleft = {300,300}, \guillemotright = {200,400},
    \textexclamdown = {100,}, \textquestiondown = {100,}, \textbraceleft = {400,200}, \textbraceright = {200,400}, \textless = {200,100}, \textgreater = {100,200}
  }
\SetProtrusion
  [ name = ahm-palatino-it ]
  { encoding = T1, family = qpl, shape = {it,sl} }
  {
    A = {50,50}, \AE = {50,}, B = {50,}, C = {50,}, D = {50,50}, E = {50,},
    F = {50,}, G = {50,}, H = {50,}, K = {50,}, L = {50,}, O = {50,},
    \OE = {50,}, P = {50,}, Q = {50,}, R = {50,}, S = {50,}, $ = {50,},
    T = {100,}, U = {50,}, V = {100,50}, W = {50,}, X = {50,}, Y = {100,50},
    b = {,50}, c = {25,}, g = {75,}, i = {25,}, m = {,50}, n = {,50},
    p = {,25}, q = {25,}, x = {,50}, 1 = {100,}, 2 = {50,}, 4 = {50,},
    7 = {50,}, . = {,500}, {,} = {,500}, : = {,300}, ; = {,300}, ? = {,300},
    & = {50,50}, \% = {100,100}, * = {200,200}, + = {150,200}, @ = {50,50}, ~ = {200,150},
    ( = {200,}, ) = {,200}, / = {100,200}, - = {300,500}, \textendash = {300,300}, \textemdash = {200,200},
    \textquoteleft = {700,400}, \textquoteright = {700,400}, \textquotedblleft = {500,300}, \textquotedblright = {500,300}, _ = {100,100}, \textbackslash = {100,200},
    \quotesinglbase = {500,500}, \quotedblbase = {400,400}, \guilsinglleft = {400,400}, \guilsinglright = {300,500}, \guillemotleft = {300,300}, \guillemotright = {300,300},
    \textexclamdown = {100,}, \textquestiondown = {200,}, \textbraceleft = {200,100}, \textbraceright = {200,200}, \textless = {300,100}, \textgreater = {200,100}
  }
\SetProtrusion
  [ name = ahm-palatino-sc, load = ahm-palatino-default ]
  { encoding = T1, family = qpl, shape = sc }
  {
    a = {50,50}, \ae = {50,}, b = {0,0}, d = {0,0}, f = {0,0}, g = {0,0},
    j = {50,}, l = {,50}, o = {0,0}, p = {0,0}, q = {0,}, r = {,0},
    t = {50,50}, y = {50,50}
  }
\makeatletter
\def \rs@qpl{qpl}
\AddToHook{selectfont}{\edef\rs@fam{\f@family}\ifx\rs@fam\rs@qpl
  \fontdimen4\font=\dimexpr\fontdimen2\font/3\relax
  \fontdimen7\font=\dimexpr\fontdimen2\font/3\relax\fi}
\makeatother

\usepackage{graphicx}
\usepackage{booktabs,array,tabularx}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage{xcolor}
\usepackage{needspace}
\usepackage{fancyhdr}
\usepackage[font=small,labelfont=sc,labelsep=period,justification=justified,singlelinecheck=true,skip=6pt]{caption}
\usepackage{hyperref}
\usepackage{bookmark}
\usepackage{aliascnt}
\usepackage[nameinlink,capitalise,noabbrev]{cleveref}
\def\AHMtitle{Hyperion-TT:}
\def\AHMsubtitle{A Verification-First Operating System Kernel for Native Higher Geometry\\ and Machine-Assisted Mathematical Discovery}
\def\AHMshorttitle{Hyperion-TT: A Verification-First Operating System Kernel}
\def\AHMauthor{Vincent Liu}
\def\AHMaffiliation{WiseMotif.ai}
\def\AHMaffiliationurl{https://wisemotif.ai}
\def\AHMemail{vincent.liu@wisemotif.ai}
\def\AHMorcid{https://orcid.org/0009-0000-8718-222X}
\def\AHMversion{Preprint \textperiodcentered\ 1.0.0}
\def\AHMdate{December 2026}
\def\AHMdoi{}
\def\AHMlicence{CC BY 4.0}
\def\AHMmsc{03B38 (primary), 68V15, 03B35, 18N60, 55U35 (secondary)}
\def\AHMkeywords{homotopy type theory, cubical type theory, univalence, simplicial type theory, trusted kernel, proof checking, normalization by evaluation}
\hypersetup{pdftitle={Hyperion-TT: A Verification-First Operating System Kernel for Native Higher Geometry and Machine-Assisted Mathematical Discovery}, pdfauthor={Vincent Liu}, pdfsubject={A proof-checking kernel for homotopy type theory with cubical and directed regimes}, pdfkeywords={homotopy type theory, cubical type theory, univalence, simplicial type theory, trusted kernel, proof checking, normalization by evaluation}}

\AtBeginDocument{\urlstyle{same}}
\numberwithin{equation}{section}

\definecolor{ahmteal}{HTML}{0B5F63}      
\definecolor{ahmrule}{HTML}{A7C2C5}
\definecolor{ahmgrey}{HTML}{4A575B}
\hypersetup{colorlinks=true,linkcolor=ahmteal,citecolor=ahmteal,urlcolor=ahmteal,filecolor=ahmteal,
  bookmarksdepth=3,pdfstartview=FitH}

\fancypagestyle{ahmfirst}{\fancyhf{}\fancyfoot[C]{\footnotesize\thepage}}
\fancypagestyle{ahmpart}{\fancyhf{}}

\makeatletter
\newcommand{\AHMmaketitle}[1]{%
  \thispagestyle{ahmfirst}%
  \begingroup\parindent\z@
  \vspace*{-6mm}%
  {\footnotesize\color{ahmgrey}\AHMversion\enspace\textperiodcentered\enspace\AHMdate\hfill
   \ifx\AHMdoi\@empty\else\href{https://doi.org/\AHMdoi}{doi:\AHMdoi}\enspace\textperiodcentered\enspace\fi
   \href{https://creativecommons.org/licenses/by/4.0/}{\AHMlicence}\par}%
  \vspace{1.4mm}{\color{ahmrule}\hrule height .4pt}%
  \vspace{12mm}%
  \begin{center}
    {\fontsize{17.28}{21.5}\selectfont\bfseries\AHMtitle\par}%
    \vspace{2.8mm}%
    {\fontsize{12}{15.2}\selectfont\itshape\AHMsubtitle\par}%
    \vspace{6.5mm}%
    {\normalsize\scshape\AHMauthor\par}%
    \vspace{1.4mm}%
    {\footnotesize\href{\AHMaffiliationurl}{\AHMaffiliation}\enspace\textperiodcentered\enspace
     \href{mailto:\AHMemail}{\AHMemail}\enspace\textperiodcentered\enspace\url{\AHMorcid}\par}%
  \end{center}
  \vspace{5.5mm}%
  {\leftskip .075\textwidth \rightskip .075\textwidth
   \fontsize{9.5}{12.4}\selectfont{\scshape Abstract.}\enspace\ignorespaces #1\par
   \vspace{2.4mm}%
   \footnotesize\textit{2020 Mathematics Subject Classification.}\enspace\AHMmsc.\par
   \vspace{.4mm}%
   \textit{Key words and phrases.}\enspace\AHMkeywords.\par}%
  \vspace{7mm}%
  \endgroup}

\newcounter{ahmpart}

\def\@secnumfont{\bfseries}
\def\ahm@needspace#1{\par\begingroup\setlength{\dimen@}{#1}\dimen@ii\pagegoal\advance\dimen@ii-\pagetotal
  \ifdim\dimen@>\dimen@ii\ifdim\dimen@ii>\z@\newpage\fi\fi\endgroup}
\def\section{\ahm@needspace{14\baselineskip}\@startsection{section}{1}{\z@}{1.75\linespacing\@plus.4\linespacing\@minus.2\linespacing}%
  {.7\linespacing}{\normalfont\fontsize{12.5}{15}\selectfont\bfseries\boldmath\raggedright}}
\def\subsection{\ahm@needspace{8\baselineskip}\@startsection{subsection}{2}{\z@}{1.15\linespacing\@plus.3\linespacing\@minus.1\linespacing}%
  {.4\linespacing}{\normalfont\normalsize\bfseries\boldmath\raggedright}}
\newcommand{\AHMkeep}[1]{\ahm@needspace{#1\baselineskip}}
\def\subsubsection{\@startsection{subsubsection}{3}{\z@}{.8\linespacing\@plus.3\linespacing}%
  {-.6em}{\normalfont\normalsize\itshape}}
\def\@pnumwidth{1.9em}
\newdimen\ahm@tocgap \ahm@tocgap=1.5em
\newcommand{\ahmtocpart}[2]{\hb@xt@4.6em{Part~#1.\hfil}#2}
\def\l@part#1#2{\addpenalty{-\@highpenalty}\addvspace{.9em\@plus.2em}%
  \begingroup\parindent\z@\leftskip4.6em\rightskip\@pnumwidth\@plus4em\advance\rightskip\ahm@tocgap
  \parfillskip-\rightskip\hyphenpenalty\@M
  \leavevmode\hskip-4.6em{\scshape #1}\nobreak\hskip\ahm@tocgap\@plus1fill\nobreak
  \hb@xt@\@pnumwidth{\hfil#2}\par\endgroup\nobreak\vskip.15em}
\def\@tocline#1#2#3#4#5#6#7{\ifnum#1>\c@tocdepth\else
  \par\addpenalty\@secpenalty\addvspace{#2}%
  \begingroup\hyphenpenalty\@M\@tempdima#4\relax
  \parindent\z@\leftskip#3\relax\advance\leftskip\@tempdima
  \rightskip\@pnumwidth\@plus4em\advance\rightskip\ahm@tocgap\parfillskip-\rightskip
  #5\leavevmode#6\nobreak\hskip\ahm@tocgap\@plus1fill\nobreak\hb@xt@\@pnumwidth{\hfil\normalfont#7}\par
  \endgroup\fi}
\def\l@section{\@tocline{1}{.3em\@plus.1em}{\z@}{2.1em}{}}
\def\l@subsection{\@tocline{2}{\z@}{2.1em}{3.1em}{}}
\def\l@subsubsection{\@tocline{3}{\z@}{5.2em}{\z@}{}}
\def\ahm@tocentry#1#2#3{\@ifempty{#2}{\hskip-\leftskip}{\@ifempty{#1}%
  {\hskip-\@tempdima\hb@xt@\@tempdima{#2.\hfil}}%
  {\hskip-\@tempdima\hb@xt@6.2em{#1~#2.\hfil}}}#3}
\def\tocsection{\ahm@tocentry}
\def\tocsubsection{\ahm@tocentry}
\def\tocsubsubsection{\ahm@tocentry}
\def\tocappendix{\ahm@tocentry}

\newtheoremstyle{ahmplain}{.9\baselineskip}{.9\baselineskip}{\itshape}{}{\bfseries}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\ (\mdseries #3)}}
\newtheoremstyle{ahmdefinition}{.9\baselineskip}{.9\baselineskip}{\normalfont}{}{\bfseries}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\ (\mdseries #3)}}
\newtheoremstyle{ahmremark}{.6\baselineskip}{.6\baselineskip}{\normalfont}{}{\itshape}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\ (#3)}}
\newcommand{\AHMsharedthm}[2]{\newaliascnt{#1}{theorem}\newtheorem{#1}[#1]{#2}\aliascntresetthe{#1}}
\theoremstyle{ahmplain}

\AHMsharedthm{proposition}{Proposition}
\AHMsharedthm{lemma}{Lemma}
\AHMsharedthm{corollary}{Corollary}
\AHMsharedthm{conjecture}{Conjecture}

\newtheorem*{theorem*}{Theorem}
\theoremstyle{ahmdefinition}
\AHMsharedthm{definition}{Definition}
\AHMsharedthm{hypothesis}{Hypothesis}
\AHMsharedthm{construction}{Construction}
\AHMsharedthm{problem}{Problem}
\theoremstyle{ahmremark}
\AHMsharedthm{remark}{Remark}
\AHMsharedthm{notation}{Notation}
\AHMsharedthm{example}{Example}
\AHMsharedthm{observation}{Observation}

\makeatother

\newcommand{\N}{\ensuremath{\mathbb{N}}}

\newcommand{\kw}[1]{\ensuremath{\mathsf{#1}}}
\newcommand{\Bool}{\kw{Bool}}
\newcommand{\true}{\kw{true}}
\newcommand{\false}{\kw{false}}
\newcommand{\Path}{\kw{Path}}
\newcommand{\PathP}{\kw{PathP}}
\newcommand{\comp}{\kw{comp}}
\newcommand{\hcomp}{\kw{hcomp}}
\newcommand{\Glue}{\kw{Glue}}
\newcommand{\glue}{\kw{glue}}
\newcommand{\unglue}{\kw{unglue}}
\newcommand{\ua}{\kw{ua}}
\newcommand{\uabeta}{\ensuremath{\mathsf{ua}\beta}}
\newcommand{\Equiv}{\kw{Equiv}}
\newcommand{\isEquiv}{\kw{isEquiv}}
\newcommand{\isContr}{\kw{isContr}}
\newcommand{\fiber}{\kw{fiber}}
\newcommand{\transport}{\kw{transport}}
\newcommand{\pathToEquiv}{\kw{pathToEquiv}}
\newcommand{\Ext}{\kw{Ext}}
\newcommand{\Two}{\ensuremath{\mathbf{2}}}
\newcommand{\Face}{\kw{Face}}

\newcommand{\conv}{\equiv}

\newcommand{\rul}[2]{\dfrac{#1}{#2}}

\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\Hyp}{\textsc{Hyperion-TT}}

\newcommand{\Appref}[1]{Appendix~\ref{#1}}
\newcommand{\rn}[1]{\hyperlink{rn:#1}{\textsc{#1}}}

\newcommand{\factTcbLines}{11{,}972}
\newcommand{\factTcbModules}{14}
\newcommand{\factRules}{133}
\newcommand{\factRulesImpl}{128}
\newcommand{\factRulesPartial}{3}
\newcommand{\factRulesPolicy}{2}
\newcommand{\factRuleFamilies}{14}
\newcommand{\factTags}{75}
\newcommand{\factTagMax}{74}
\newcommand{\factRuleSet}{13}
\newcommand{\factFormatVersion}{1}
\newcommand{\factRegistryMain}{0}
\newcommand{\factRegistryGpu}{132}
\newcommand{\factPackagesGpu}{134}
\newcommand{\factCratesMain}{6}
\newcommand{\factTests}{277}

\newcommand{\factSuites}{42}
\newcommand{\factExamples}{28}

\newcommand{\factExamplesSec}{2.2}

\newcommand{\factExamplesWithAxioms}{11}

\newcommand{\factAxiomDecls}{49}
\newcommand{\factFuzzForms}{80{,}920}
\newcommand{\factFuzzHeads}{68}
\newcommand{\factFuzzLeaves}{17}
\newcommand{\factFuzzPlaces}{10}
\newcommand{\factFuzzRandom}{4{,}000}
\newcommand{\factFuzzBeforeKeyword}{3{,}167}
\newcommand{\factFuzzBeforeRandom}{142}
\newcommand{\factBenchGate}{15}
\newcommand{\factBenchNoise}{50}
\newcommand{\factBenchShared}{2{,}372}

\newcommand{\factAccelLanes}{823}
\newcommand{\factAccelResident}{530}
\newcommand{\factAccelThreadsBig}{7{,}518}
\newcommand{\factAccelResidentBig}{8{,}252}
\newcommand{\factAccelThreadsMid}{3{,}419}
\newcommand{\factAccelResidentMid}{1{,}915}
\newcommand{\factDedekindOne}{6}
\newcommand{\factDedekindTwo}{168}
\newcommand{\factRsSteps}{8{,}000{,}000}
\newcommand{\factRsNodes}{100{,}000}
\newcommand{\factRsDecls}{16{,}384}
\newcommand{\factRsBytesMiB}{8}
\newcommand{\factRsDepth}{256}
\newcommand{\factRsBranches}{1{,}024}
\newcommand{\factRsLiterals}{256}
\newcommand{\factRsMemoExp}{18}
\newcommand{\factRsReadbackSteps}{100{,}000}
\newcommand{\factRsStackMiB}{8}
\newcommand{\factMemoRounds}{6}
\newcommand{\factMemoRoundsPass}{1}
\newcommand{\factAbOldPass}{3}
\newcommand{\factAbNewPass}{1}
\newcommand{\factAbRounds}{4}
\newcommand{\factMemoAfterRounds}{3}
\newcommand{\factMemoAbRounds}{4}
\newcommand{\factMemoAbRuns}{8}
\newcommand{\factMemoLines}{27}
\newcommand{\factMemoDeltaMin}{3.5}
\newcommand{\factMemoDeltaMax}{5.3}
\newcommand{\factIdleLow}{15}
\newcommand{\factIdleHigh}{20}

\begin{document}
\AHMmaketitle{\Hyp{} is a proof-checking kernel for homotopy type theory, written in Rust. Its trusted part has \factTcbLines{} lines, no dependencies and no unsafe code, and a single core decides the judgements of three regimes: strict dependent type theory; De Morgan cubical type theory with composition, \Glue{} types and higher inductive types; and a directed regime with the type~$\Two$, extension types and topes. The core decides the three regimes that the systems we compare with implement separately, and a rule of the kernel makes transport along \ua{} compute definitionally for variable $e$ and $x$. In the libraries that accompany the kernel, univalence is a theorem, $\Sigma\,(u : \Equiv\,A\,B \to A = B).\ \isEquiv\,u$, derived without axioms, with that rule as the only addition to the calculus. We describe the calculus, the implementation (an interned term arena, normalization by evaluation with typed spines, and a face lattice held in machine words), the argument for trusting the kernel, and a layer of search and acceleration that lies outside the trusted base and whose output the kernel rechecks in every case. Results are compared with Cubical Agda and Rzk on shared statements. We report measured performance together with its protocol, including a regression found and repaired by interleaved comparison, and a negative result: on the search spaces we have, a GPU filter does not outperform a multithreaded CPU. The limits are part of the result. The meta-theory of the combined calculus is not mechanized, and definitional $\uabeta$ is a kernel rule justified by an argument given in the text and not checked by any external system. No mathematical discovery is claimed; the paper reports a system.
}
\clearpage
\setcounter{tocdepth}{2}
{\footnotesize\linespread{0.94}\selectfont\tableofcontents}
\clearpage

\section{Introduction}\label{sec:intro}

When equality in a proof assistant is the inductive identity type, univalence and higher inductive types have to be postulated. A statement that is moved along an equivalence then carries the transport as an explicit term, and every such term has to be shown compatible with the operations around it. Cubical type theories remove this obligation in the cases they cover. With composition and \Glue{} types, transport along $\ua\,e$ computes~\cite{CCHM}, and higher inductive types receive judgemental computation rules~\cite{CHM}. For synthetic $(\infty,1)$-category theory, Riehl and Shulman give a type theory with shapes, topes and extension types in which the Segal and Rezk conditions can be stated~\cite{RS}.

Each of these theories has been implemented in a separate system: Cubical Agda implements the cubical regime and Rzk the directed one, and neither implements both; in each, the checker is part of a larger program. \Hyp{} is built on the opposite arrangement. One core, written in Rust with unsafe code forbidden at the crate level and with no dependencies, decides the judgements of all three theories. The strict fragment is its common base; the cubical and directed fragments are reached from it by constants under an interval binder, and a single discipline keeps the regimes apart, namely that a context bind at most one kind of interval variable. The trusted part has \factTcbLines{} lines, a size at which a line-by-line audit against a catalogue of rules is possible (\Cref{sec:trust}).

The gain is not only the size. Each of the systems we compare with covers one regime and leaves another theory to a different program; the arrangement here covers all three in one core. The kernel owns its terms in one interned arena, so that equality of handles is a constant-time test and structure is shared without a garbage collector; conversion is type-directed, every resource is bounded, and a hostile package therefore receives an answer rather than a crash (\Cref{sec:impl}). The same core carries a reduction of its own, under which transport along $\ua$ computes definitionally for variable $e$ and $x$ (\Cref{sec:uabeta}); the cubical systems reduce the closed instances and stop there. The rule is argued from the five-step composition and carries an explicit condition, and \Cref{sec:uabeta} states that condition without qualification.

\paragraph*{Terminology.}
The title uses four phrases that we restrict as follows. An \emph{operating-system kernel} is, here, an architectural arrangement and nothing more. One small component performs the only privileged operation, namely the acceptance of a declaration into a snapshot of checked declarations. The front end, the driver with its parallelism and cache, the tactic engine and the accelerators run without privilege: they can only request that operation, and the kernel alone decides the request. The paper claims this structural analogy and no scheduling, memory management or device management. \emph{Verification-first} means that an output of an unprivileged service has no standing until the kernel has replayed it. \emph{Native higher geometry} refers to the three regimes and to the libraries of \Cref{sec:cases}, whose limits are stated there. \emph{Machine-assisted mathematical discovery} names the domain for which the system is intended; it is not a result of this paper, and we claim no discovery.

\paragraph*{Contributions.}
Each of the following concerns the system as implemented.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em,itemsep=2pt]
\item A calculus with three regimes and a separation discipline, under which a context binds at most one kind of interval variable, and an account of two-level type theory as a consequence of that discipline (\Cref{sec:calculus}).
\item Univalence as a theorem, with $\pathToEquiv\,(\ua\,e) = e$ as an equality of paths, and a conversion rule that makes transport along $\ua$ compute definitionally. The proofs of the libraries use that rule, and \Cref{sec:uabeta} sets out its status.
\item Higher inductive types in the pattern of Coquand, Huber and M\"ortberg, propositional extensionality, and the associativity of Segal composition, all derived without axioms and replayed from the empty snapshot (\Cref{sec:cases}).
\item An implementation based on an interned arena, normalization by evaluation with typed spines and a face lattice in machine words, with a budget on every resource (\Cref{sec:impl}).
\item The argument for trusting the kernel: a line audit, a catalogue of \factRules{} rules, mutation and malformed-input tests, an analysis of a defect in the side conditions of composition that testing had not revealed, and a comparison with Cubical Agda and Rzk (\Cref{sec:trust}).
\item A search layer outside the trusted base, with vector instructions, threads and a GPU backend, each checked against a scalar reference, and a measurement in which the GPU does not outperform the CPU (\Cref{sec:search,sec:eval}).
\end{enumerate}

\paragraph*{Scope and status.}
The paper describes version 1.0.0 of the system as it stands. Every number in the text is a measurement of that version or is taken from the comparison material listed in \Appref{app:artifacts}. We establish that the kernel accepts the libraries of \Cref{sec:cases} and rejects the negative cases of \Cref{sec:trust}. We do not establish the soundness of the calculus as a whole: the meta-theory is not mechanized, and the claim that the three regimes combine soundly rests on published models (\Cref{sec:limits}). The libraries mechanize statements that are already known.

\paragraph*{Plan of the paper.}
\Cref{sec:design} states the design principles and the architecture, and \Cref{sec:calculus} the calculus. \Cref{sec:impl} describes the implementation. \Cref{sec:trust} gives the trust argument, \Cref{sec:cases} the case studies, \Cref{sec:search} the search layer and \Cref{sec:eval} the measurements. \Cref{sec:limits} lists what is missing and discusses related work.

\section{Design principles and architecture}\label{sec:design}

\subsection{Principles}
The design follows from one decision: a single core decides the judgements of all three regimes, and every mechanism that is expensive, fallible or parallel is kept outside it. Four commitments follow from that decision, and each is enforced by a check that \Cref{sec:trust} describes.

\emph{Soundness takes precedence over completeness.} The core language has no metavariables, implicit arguments, coercions or cumulative universes; universe levels are explicit, and $\mathsf{U}(k) : \mathsf{U}(k{+}1)$. An assumption enters either as an explicit $\Pi$-binding or as an opaque declaration, that is, a type without a body, which a library must disclose. Where no rule covers a case, the kernel does not guess.

\emph{Minimality.} No tag and no rule of the trusted base serves a single branch of mathematics. A construction needed by one library is defined in that library from the constructors of the core.

\emph{Performance is kept apart from trust.} The trusted code is pure: it performs no input or output, starts no thread and keeps no global state. Caches, parallelism, search, accelerators and the server for external tools live outside it and act on the kernel only through entry points that check.

\emph{Answers and budgets.} A judgement receives one of three answers. It is accepted; or it is rejected, as an invalid encoding, an ill-scoped term or an ill-typed term; or it is undecided, because no rule covers the case or because a resource budget ran out. Every answer names the rule that decided it, and any answer other than acceptance leaves the snapshot unchanged. A difference in hash is never evidence of inequality (rule \rn{Conv-Hash}): terms that differ structurally are compared by type-directed conversion and are not rejected for the difference alone.

\subsection{Architecture}
\Cref{fig:arch} shows the layers. The front end reads a source file, parses the surface syntax, expands declarations and emits core terms in the package format of \Cref{sec:format}. The kernel decodes a package and checks its declarations one at a time against the snapshot built so far. It can replay a whole package from the empty snapshot, which we call the cold check, or append a single declaration to an existing snapshot; the second operation is the basis of incremental checking and of the probing of candidates by the search layer. The driver checks independent blocks of declarations in parallel and caches results by content. The tactic engine and the accelerators propose terms. None of the services outside the kernel can cause the kernel to accept what it would not accept in a cold replay.

\begin{figure}[!ht]
\centering
\includegraphics[width=\textwidth]{fig/fig-arch.pdf}
\caption{The layers of the system. Every service outside the kernel can only request the acceptance of a declaration; the GPU backend is a separate workspace.}\label{fig:arch}
\end{figure}

The workspace has \factCratesMain{} crates. The kernel and the accelerator crate have no dependencies; the other four depend only on crates of the workspace, and the lock file of the workspace lists \factRegistryMain{} registry packages. The GPU backend is a separate workspace with its own lock file, in which \factRegistryGpu{} of \factPackagesGpu{} packages come from a registry. It is never linked into the checker.

\subsection{The declaration language}
Most mathematics is not written in core terms. The front end accepts a small surface language whose forms mirror the objects of the libraries: a category, a topos, a geometric morphism, a geometry, a structure, a structured map, a derived affine scheme and a derived scheme. The grammar and the six groups of terms are stated in \Cref{sec:language,sec:terms}, and the contract between the front end and the kernel in \Cref{sec:elab}; \Cref{sec:libbase} explains why that language carries no inference. Each class has a fixed skeleton of named fields, and a field type may depend on the fields before it, so that a declaration elaborates to a $\Sigma$-record. A field given as a term contributes its component. A field given without a term becomes an obligation, which the front end emits as an opaque declaration of the stated type; the kernel sees only core terms and opaque declarations, checks the type of each obligation like any other, and does not know which source form produced it.

The record and its projections are checked, so a category with a declared Segal condition is a term of a dependent record type whose components are the objects, the arrows and the witnesses. The parts that a library has not proved remain visible as named obligations and not as silent assumptions, and a listing of the open obligations of a declaration set accompanies the compiled file. The samples that accompany the kernel include a category over a Segal interface with the two obligations of unit and associativity, and a two-object category on the type $\Two$; both replay from the empty snapshot.

\section{The calculus}\label{sec:calculus}

The core language has \factTags{} node constructors, numbered $0$ to $\factTagMax$, and its rules are collected in a catalogue of \factRules{} rules in \factRuleFamilies{} areas (\Cref{tab:rules}); a package declares the version of the rule set for which it was written, and the current version is~\factRuleSet{}. This section states the judgements and the rules on which the claims of the paper depend. A rule that the text cites is given a name, which links to its statement in \Appref{app:rules}.

\subsection{Judgements, regimes and the separation discipline}\label{sec:regimes}
There are five forms of judgement: $\Gamma \vdash A\ \mathsf{type}$, $\Gamma \vdash t : A$, $\Gamma \vdash A \conv B$, $\Gamma \vdash t \conv u : A$ and $\Gamma \vdash \varphi : \Face$. Checking is bidirectional. An abstraction or a pair is checked against a given type, and an annotation $\mathsf{Ann}(t,A)$ marks a place at which a type cannot be inferred. Conversion is directed by the type: at a $\Pi$-type both sides are applied to a fresh variable, at a $\Sigma$-type the projections are compared in turn, and at a path type or an extension type both sides are applied to a fresh dimension, which gives the $\eta$-rules. Any two elements of an order type $s \le t$ are convertible (rule \rn{Conv-Proof}).

A context is a list of ordinary variables and of interval variables of at most one kind,
\[
\Gamma ::= \cdot \mid \Gamma, x : A \mid \Gamma, i : \mathbb{I} \mid \Gamma, s : \Two .
\]
The \emph{separation discipline} (\rn{Separation}) is the requirement that a context bind at most one kind of interval variable. Once an interval variable is bound, only the types and terms of that regime may be mentioned, although closed types of a lower regime may occur as constants. \Cref{fig:regimes} and \Cref{tab:regimes} show the three regimes.

\begin{figure}[!ht]
\centering
\includegraphics[width=\textwidth]{fig/fig-regimes.pdf}
\caption{The three regimes and the separation discipline.}\label{fig:regimes}
\end{figure}

\begin{table}[t]
\centering\small
\begin{tabularx}{\textwidth}{@{}l >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}X@{}}
\toprule
Regime & Interval & Type formers added to the common core\\
\midrule
S, strict & none & $\Pi$, $\Sigma$, $\Bool$, $\N$, universes $\mathsf{U}(k)$\\
C, cubical & $\mathbb{I}$: $0$, $1$, $\wedge$, $\vee$, $\neg$ & $\PathP$, $\comp$, $\Glue$, universe composition, higher inductive types\\
D, directed & $\Two$: $0$, $1$, $\wedge$, $\vee$, no $\neg$ & the type $\Two$, $\le$, extension types $\Ext$, topes, the shape layer\\
\bottomrule
\end{tabularx}
\caption{The three regimes. The strict regime is the common core in a context without interval variables.}\label{tab:regimes}
\end{table}

\paragraph*{Two-level type theory as a consequence.}
The strict regime is the fragment without interval variables, and the cubical and directed regimes are the fibrant fragments. The two are joined by constants, that is, by closed lower-regime types that occur under an interval binder, and by theorems in libraries, such as the passage from an isomorphism to a path in a complete Segal space. A crisp variable is a variable of a context that has no interval binder, so no modal rule is needed. We offer this reading as a design argument: the discipline gives a configuration of the same shape as the usual two-level picture~\cite{ACKS}, without a fourth syntax. The meta-theory of the combined calculus is not mechanized (\Cref{sec:limits}). Mixed faces, such as a cubical path indexed by a directed variable, are not supported. The consequence is that the kernel cannot state a path between two $\infty$-categories or a cubical family over a directed variable; the libraries of \Cref{sec:cases} need neither.

\subsection{The cubical regime}
\paragraph*{Dimensions and faces.}
Dimension terms form the free De Morgan algebra on the dimension variables, in which $i \wedge \neg i \neq 0$. Face formulas are cofibrations over the atoms $(i = 0)$ and $(i = 1)$, and in them $(i = 0) \wedge (i = 1)$ is $\bot$. The two algebras are kept apart deliberately. A dimension is not a face, and each has its own normal form (\Cref{sec:impl}). Rules \rn{Dim-Meet}, \rn{Face-Join}, \rn{Face-Forall}, \rn{Face-Imp} and \rn{Face-Canon} fix the algebra, and two faces are equal if and only if their canonical sets of branches are equal.

\paragraph*{Paths.}
The type $\PathP(A,a,b)$ has the introduction and elimination rules
\[
\rul{\Gamma, i : \mathbb{I} \vdash t : A(i)\qquad t(0) \conv a\qquad t(1) \conv b}{\Gamma \vdash \lambda i.\,t : \PathP(A,a,b)}
\]
\[
\rul{\Gamma \vdash p : \PathP(A,a,b)\qquad r\ \text{a dimension term}}{\Gamma \vdash p\,r : A(r)}
\]
(\rn{Path-Ends}, \rn{Path-App}), and application to an abstraction computes by $\beta$. The conversions $p\,0 \conv a$ and $p\,1 \conv b$ also hold for a neutral path $p$, because the type of a neutral term is recorded with it (\rn{Neutral-Type}).

\paragraph*{Composition and its three side conditions.}
A composition takes a family, a base and a system of walls and yields an element of the family at $1$. Its formation rule is
\[
\rul{\begin{gathered}\Gamma, i : \mathbb{I} \vdash A\ \mathsf{type}\qquad \Gamma \vdash a_0 : A(0)\\ \Gamma, \varphi_k, i : \mathbb{I} \vdash u_k : A\qquad (\mathrm{a}),(\mathrm{b}),(\mathrm{c})\end{gathered}}{\Gamma \vdash \comp^i A\,[\varphi_k \mapsto u_k]\,a_0 : A(1)}
\]
where the side conditions are the three premises of Cohen, Coquand, Huber and M\"ortberg~\cite{CCHM}, which the kernel enforces on every composition:
\begin{enumerate}[label=(\alph*),leftmargin=2.2em,itemsep=1pt]
\item each $\varphi_k$ lives in a context without $i$; this is decided semantically in the face lattice by $\varphi_k \Leftrightarrow \varphi_k(i/0)$ (\rn{Comp-Face});
\item on every branch of $\varphi_k$ the wall at $i = 0$ is convertible to the base, $\Gamma,\varphi_k \vdash u_k(0) \conv a_0$ (\rn{Comp-Base});
\item the walls agree where their faces overlap, $\Gamma, \varphi_j \wedge \varphi_k, i : \mathbb{I} \vdash u_j \conv u_k$ (\rn{Comp-Overlap}), the composition dimension being taken as a fresh variable.
\end{enumerate}
Homogeneous composition $\hcomp$ is composition in a constant family. Two reductions concern sets. When no wall is active, a composite in $\Bool$ or $\N$ is its base. When every active wall already reaches the base at $i = 1$, the composite is again the base, since a path in a discrete type that ends where it starts is that point (\rn{Comp-Discrete}). A composition whose family is neutral does not reduce; it is a value whose eliminations are neutral and carry the top type of the family (\rn{Neutral-Comp}). When a restriction decides a face, or turns a neutral family into a type former, the composition rule is applied again to the restricted closure (\rn{Comp-Restrict}).

An earlier version of the checker enforced only part of (b) and none of (a) and (c); \Cref{sec:gl4} describes three terms that it admitted, each of which made $\true \conv \false$ derivable.

\subsection{Glue types, univalence and universe composition}\label{sec:glue}
\paragraph*{Equivalences.}
The preferred definition is that of the cubical papers,
\[
\Equiv\,T\,A \;=\; \Sigma\,(f : T \to A).\ \Pi\,(y : A).\ \isContr\,(\fiber\,f\,y),
\]
and \rn{Glue-Equiv} accepts, in this order, that form, a record $(f, g, \eta, \varepsilon)$ of four fields, and a strict isomorphism of two fields whose two laws hold on fresh variables. The last two are admitted because a quasi-inverse, or a strict isomorphism, yields an equivalence in the cubical model.

\paragraph*{$\Glue$.}
The type $\Glue\,[\varphi \mapsto (T,e)]\,A$ is $T$ on the face $\varphi$ and $A$ elsewhere. For $\glue\,[\varphi \mapsto t]\,a$ the side condition $e.\mathsf{fwd}\,t \conv a$ is checked on $\varphi$ only, by conversion under the face (\rn{Glue-Side}, \rn{Conv-Face}), and $\unglue$ projects to $A$. Composition in a $\Glue$ family follows the five steps of Appendix~A of~\cite{CCHM}: compose the base; compose the part on the face; apply the equivalence to the composite and take the centre of the fibre; correct the base by a composition along the fibre path; and glue (\rn{Glue-Comp}). The projection is chosen from the faces and is the forward map, the identity or $\unglue$. The fibre path used in the correction is built by a meta-level construction of seven segments. The construction yields an ordinary core term that the checker typechecks like any other (\rn{Fibre-Path}), so nothing about it needs to be trusted beyond the checker.

\paragraph*{Univalence.}
Put $\ua\,e = \lambda i.\,\Glue\,[(i=0) \mapsto (A,e)]\,B$; the endpoints of $\ua\,e$ are then $A$ and $B$ by definition. A composition in the universe with one wall, whose face and family do not mention the composition dimension, is the $\Glue$ type built from $\pathToEquiv$ of the reversed family (\rn{Univ-Comp}). With several walls the faces are merged by $\vee$, and the types and equivalences are folded into a chain of face splits $\kw{fsplit}\,\varphi\,a\,b$, which is $a$ on $\varphi$ and $b$ elsewhere; the $\Glue$ keeps a single face (\rn{Split-Merge}). Before a merged composition is built, conditions (a)--(c) are checked once more, and if they fail the composite remains a pending value. A transport along a merged equivalence may therefore be undecided, which \Cref{sec:limits} lists among the open items.

The library proves without axioms that $\pathToEquiv\,(\ua\,e) = e$ as a path and that $\ua$ is itself an equivalence, so that $\Sigma\,(u : \Equiv\,A\,B \to A = B).\ \isEquiv\,u$ is inhabited by $\ua$ (\Cref{sec:cases}). Transport along $\ua\,e$ computes definitionally, and the status of that rule is the subject of the next subsection.

\subsection{\texorpdfstring{Definitional $\uabeta$}{Definitional uaBeta}}\label{sec:uabeta}
\paragraph*{The rule.}
Let $B$ be a base that does not mention the composition dimension, let $e : \Equiv\,A\,B$, and consider a composition without walls over the family $\Glue\,[(i=0) \mapsto (A,e)]\,B$. The kernel reduces the composite directly to the base element mapped across the equivalence,
\[
\transport\,(\ua\,e)\,x \;\conv\; (\kw{fst}\,e)\,x .
\]
For the reverse orientation, where the face is $(i=1)$, the composite is the centre of the contractible fibre, $\kw{fst}\,(\kw{fst}\,(\kw{snd}\,e\ y))$. This rule makes transport along $\ua$ compute for variable $e$ and $x$. It is a separate reduction of the kernel: the five-step construction of \Cref{sec:glue}, evaluated at an abstract base, does not produce it.

\paragraph*{The argument.}
We read the five steps in the case at hand. The face of the family at $i = 1$ is $\bot$ and there are no walls, so the part on the face and the gluing are void. The first step composes $\unglue\,x$, which at $i = 0$ is $e.\mathsf{fwd}\,x$, in the constant family $B$ with an empty system, and the correction step composes once more in $B$ with an empty system. The composite is
\[
\comp^{j} B\,[\,]\,\bigl(\comp^{i} B\,[\,]\,(e.\mathsf{fwd}\,x)\bigr),
\]
and the rule discards the two outer compositions. The rule therefore amounts to the five-step construction together with the equation
\[
\comp^{i} B\,[\,]\,b \;\conv\; b \qquad (i\ \text{not free in}\ B), \tag{R}
\]
that is, with \emph{regularity} of composition on the base of a $\Glue$. The kernel already uses (R) wherever the type is known: for $\Bool$ and $\N$ because they are discrete, and for the universe. It uses (R) for no other neutral type. The rule extends it to a neutral $B$ in the base position of a $\Glue$ composition, and to nothing else.

\paragraph*{Status.}
Three points delimit what is claimed. First, the rule is a definitional equation of the kernel justified by the argument above. Equation (R) does not follow from the rules of~\cite{CCHM} for an arbitrary base type, so the argument is conditional on a Kan structure in which (R) holds, and we have not constructed a model of the whole calculus with that property. Second, no external system checks the rule. Cubical Agda proves $\uabeta$ as a path, by a library lemma on transport in a constant family. Both systems accept the closed instances, such as $\transport\,(\ua\,\kw{not})\,\true \conv \false$ (\Cref{sec:cross}), but Cubical Agda does not accept the open instance by reflexivity, because it does not reduce a transport along a constant family at an abstract type. We draw no conclusion in either direction from this difference. Third, every declaration whose check uses the rule inherits the condition. To find the libraries that use it, we disabled the rule in a copy of the kernel outside the trusted tree and checked all \factExamples{} example libraries. Four fail: those for univalence, for the two-sided form of univalence, for propositional extensionality, and for higher inductive types, whose circle covering uses a closed instance. The first declaration to fail is the statement of $\uabeta$ in the first three libraries and the winding computation in the fourth. The libraries for Segal associativity and for universe composition do not use the rule. The check stops at the first failure, so the list of dependent declarations is not exhaustive.

\paragraph*{An example.}
The simplest computation that depends on the rule is the transport of $\true$ along $\ua\,\kw{not}$, where $\kw{not} : \Equiv\,\Bool\,\Bool$ is the equivalence given by negation. By definition $\transport\,(\ua\,\kw{not})\,\true$ is the composition $\comp^i\,(\Glue\,[(i=0) \mapsto (\Bool,\kw{not})]\,\Bool)\,[\,]\,\true$ with an empty system. The base $\Bool$ is constant, the face $(i=0)$ determines an endpoint, and the composite is therefore the base element mapped across the equivalence, $\kw{not}\,\true$, which evaluates to $\false$. The same computation for $\transport\,(\ua\,\kw{not})\,\false$ gives $\true$. In the circle library the computation of \Cref{sec:cases}, $\transport\,(\kw{code}\ \kw{loop})\,\true \conv \false$, reduces to this one.

\subsection{The directed regime}\label{sec:directed}
Following Riehl and Shulman~\cite{RS}, $\Two$ is a type with endpoints $0_2, 1_2$ and an eliminator $\mathsf{two\text{-}elim}$, and $s \le t$ is a proposition type, proof-irrelevant in conversion (\rn{Conv-Proof}). A \emph{tope} is a positive formula over the order atoms $u \le v$, built with $\wedge$ and $\vee$ and without negation; an endpoint equation $u = 0$ is the atom $u \le 0$. A tope is stored as a disjunction of conjunctive branches. A branch is satisfiable if its closure under reflexivity, transitivity and the axioms $0 \le x \le 1$ does not derive $1 \le 0$, and a branch implies a conjunction if every edge of the conjunction lies in its closure (\rn{Order}, \rn{Order-Width}, \rn{Tope-Wf}). A branch may have at most $62$ free coordinates besides the two endpoints; beyond that the answer is a resource limit.

Extension types $\Ext(n,\varphi,A,\mathit{walls})$ bind $n \le 3$ directed variables, and the tope of each wall must imply $\varphi$. Introduction checks the body on every branch of every wall, as for the wall of a composition, and elimination substitutes dimension terms and computes on the boundary (\rn{Ext}). The arrow type $\mathsf{Hom}(A,x,y)$ abbreviates $\Ext(1,\partial\Delta^1,\lambda i.A,[i \le 0 \mapsto x,\ 1 \le i \mapsto y])$ and exists only in that form after checking (\rn{Hom-Ext}).

Elimination of a disjunction, $\mathsf{rec\text{-}or}\,\varphi\,\psi\,a\,b$, requires $\varphi \vee \psi$ to hold in the \emph{current tope context}. This context is a stack of assumptions that is extended only while a wall of an extension type is checked, since a wall is used on its face alone (\rn{Tope-Or}). The body of an extension abstraction carries no assumption and must be total. A partial elimination inside a body would give a term of type $\Path\,\Bool\,\true\,\false$, which is empty in the cubical-set model; the kernel rejects such a term, and a test confirms the rejection.

\paragraph*{The shape layer.}
The associativity of Segal composition needs the Segal condition at the function type $A^{\Two}$, whose elements must be functions. The arrows of the kernel are elements of an extension type, not of $\Pi\,(s : \Two).\,A$, and a test confirms that the kernel does not relate the two. The \emph{shape layer} repairs this by making shapes into types. The type $\mathsf{TExt}(n,\varphi,A,\mathit{walls})$ binds $n \le 3$ ordinary variables of type $\Two$; its elements are ordinary functions, the forgetful map $\lambda t.\,h\,t$ is a term, and application is substitution (\rn{Shape}). Disjunction elimination over shape topes and a pointwise composition for shape types (\rn{Shape-Or}) are what the associativity proof of \Cref{sec:cases} uses.

\subsection{Higher inductive types}\label{sec:hits}
A higher inductive type is declared by a type former and a table of constructors $c : (x : A(z))\,[\vec r]\,D(z)\,[\varphi(\vec r) \mapsto e(z,x,\vec r)]$, in the pattern of Coquand, Huber and M\"ortberg~\cite{CHM}. The kernel implements a restricted instance of that pattern. The type is not indexed but may have parameters. It occurs only as $H(z)$ or as a path $\Path\,H(z)\,x\,y$ between earlier recursive arguments, which is strict positivity (\rn{Hit-Pos}). The boundary faces are exactly the boundary of the cube $\partial\vec r$, and a boundary term may use only the recursive arguments, applications of recursive paths and earlier constructors (\rn{Hit-Bdry}). A constructor equals its boundary term on the boundary faces. Elimination has one case per constructor, with the iterated $\PathP$ type, and computes on constructors and on formal $\hcomp$ (\rn{Hit-Elim}). Composition in a constant family of a higher inductive type is the formal $\hcomp$; in a varying family it is a transport followed by a homogeneous composition (\rn{Transp}), with the correction for path constructors given in~\cite{CHM}. Coquand, Huber and M\"ortberg leave the precise statement of the general pattern as future work, and the instance implemented here is ours; it is smaller than any general statement.

\section{The surface language}\label{sec:language}

Every library that accompanies the kernel is one text file in a single surface language. The language is deliberately small: it contains the nine declaration classes of \Cref{sec:declarations}, the constructs of the calculus of \Cref{sec:calculus}, and nothing else. It has no macros, no notation, no implicit arguments, no user-defined syntax, no strings and no pragmas, and no type inference beyond the checking of what is written. A file fixes the core terms that elaborate from it, and no construct in a file can extend the grammar that reads it. This section states the grammar and the contract by which a file reaches the kernel; the excerpt of \Cref{sec:excerpt} shows both at work.

The choice keeps the boundary of \Cref{sec:trust} visible in the source. A reader of a library file can see every binder, every universe level and every face of a composition, because the language has no device that supplies them silently. The same property serves the tools outside the kernel: a tactic emits forms of the same grammar, so a candidate produced by search is elaborated and checked along the one path that a hand-written file takes.

\subsection{Files and forms}\label{sec:forms}
A file is a sequence of forms. The reader works on bytes and has no separate tokenizer: an atom is a maximal run of bytes that are not ASCII white space, a parenthesis or a semicolon, and a list is a parenthesized sequence of atoms and lists. A semicolon begins a comment that ends at the next newline, and white space and comments separate forms without otherwise contributing to them. The general shape of a form is
\[
\langle\textit{file}\rangle ::= \langle\textit{form}\rangle^{*},
\qquad
\langle\textit{form}\rangle ::= \texttt{(}\;\langle\textit{head}\rangle\;\langle\textit{operand}\rangle^{*}\;\texttt{)},
\]
where the head is an atom and the operands are atoms or forms.

The first atom of a form selects its reading, and a form whose head is neither a keyword nor a name in scope is an error, never a silent application. Application has a form of its own, \texttt{(\textit{f} \textit{a} \textit{b})}, and it is read as left-nested application when \textit{f} is a bound variable or a global name. An atom that is not a keyword is a name; decimal numerals occur only where the grammar admits a number, namely a universe level and an endpoint of an interval. Lists nest at most 256 deep, which is the recursion limit of the kernel, so a file that the reader accepts cannot demand a depth that the checker refuses on that ground alone.

\subsection{Declarations}\label{sec:declarations}
A file declares names with four kinds of form. A definition carries its type and its body; an axiom carries its type alone and enters the snapshot as an opaque declaration; a data form declares a higher inductive type with its constructors; and a class form expands into a record and a list of obligations.
\[
\begin{aligned}
\langle\textit{def}\rangle &::= \texttt{(def}\;\textit{name}\;\langle\textit{term}\rangle\;\langle\textit{term}\rangle\texttt{)},\\
\langle\textit{axiom}\rangle &::= \texttt{(axiom}\;\textit{name}\;\langle\textit{term}\rangle\texttt{)},\\
\langle\textit{data}\rangle &::= \texttt{(data}\;\textit{name}\;\texttt{((}\textit{x}\;\langle\textit{term}\rangle\texttt{)}\ldots\texttt{)}\;k\;\langle\textit{ctor}\rangle\ldots\texttt{)}.
\end{aligned}
\]
A class form is written $\texttt{(}C\;\textit{name}\;\langle\textit{clause}\rangle^{*}\texttt{)}$, where $C$ ranges over the nine classes of \Cref{tab:classes}. Names share one namespace, and a form may refer only to names declared before it; a dimension variable lives in a namespace of its own and is bound by a binder that carries no type. A file compiles in order, and the snapshot after a prefix of the file is the state in which the next form is checked.

A data form names its parameters, its universe level and its constructors. A constructor is written as its name, the types of its arguments, the dimension variables of its path arguments, and a wall list:
\[
\langle\textit{ctor}\rangle ::= \texttt{(}\textit{name}\;\texttt{((}\textit{x}\;\langle\textit{term}\rangle\texttt{)}\ldots\texttt{)}\;\texttt{(}\textit{i}\ldots\texttt{)}\;\langle\textit{walls}\rangle\texttt{)},
\]
\[
\langle\textit{walls}\rangle ::= \texttt{[]} \mid \texttt{(wall}\;\langle\textit{face}\rangle\;\langle\textit{term}\rangle\;\langle\textit{walls}\rangle\texttt{)}.
\]
The dimensions bound by a constructor become the arguments of its constructor term, which is written \texttt{(con~\textit{data}~\textit{ctor}~(\textit{params})~(\textit{args})~(\textit{dims}))}. The walls must agree on their common faces, and the kernel checks that agreement as it checks any other composition. Elimination is written \texttt{(hit-elim~(\textit{x})~\textit{motive}~\textit{scrutinee}~\textit{case}\ldots)}, with one case for each constructor in the order of declaration. The circle of \Cref{sec:cases} is four lines in this grammar: a point constructor, a path constructor whose wall list identifies the two endpoints, and the two terms that name them.

A class form writes one object of the library vocabulary. The nine classes have fixed skeletons, and the field names and their order are part of the language.
\begin{table}[t]
\centering
\begin{tabularx}{\textwidth}{@{}lX@{}}
\toprule
\textbf{Class} & \textbf{Fields, in order} \\
\midrule
\texttt{category} & carrier, segal, complete \\
\texttt{topos} & category, site, localization, left-exact, accessible \\
\texttt{geom} & inverse, direct, adjunction, left-exact \\
\texttt{geometry} & tests, finite-limits, idempotent, admissible \\
\texttt{structure} & functor, left-exact, covers \\
\texttt{structured} & carrier, structure \\
\texttt{structured-map} & underlying, natural, cartesian \\
\texttt{derived-affine} & algebra, presentation \\
\texttt{derived-scheme} & chart, atlas \\
\bottomrule
\end{tabularx}
\caption{The nine declaration classes and the fields of each. A field type may depend on the fields before it, so the skeleton is a telescope and the declaration a dependent record.}\label{tab:classes}
\end{table}
A clause is an ordering of the universe level, \texttt{(at $k$)}, a field \texttt{(field $f$ $T$ $t$)}, or an obligation \texttt{(obligation $o$ $T$)}. A field with a term contributes its component; a field without one becomes an obligation named after the declaration and the field. The class expands to a $\Sigma$-record whose components follow the skeleton, and the front end emits the record, its projections and each obligation as an opaque declaration of the stated type. The kernel checks every emitted term and every obligation type as it checks a definition written by hand, and it does not see the class that produced them.

The declaration language is the point at which the vocabulary of higher geometry enters the system without entering the trusted base. A category, a topos, a geometry and a derived scheme are records over the core, with the witnesses that a library supplies and the obligations that it leaves open. None of the nine classes is a rule of the kernel, and a new class, were one added, would be a new expansion on the untrusted side and not a new judgement.

\subsection{Terms, dimensions and faces}\label{sec:terms}
The term forms fall into six groups. The first holds the type formers and their elements: \texttt{(U $k$)} for the universe of level $k$, \texttt{(pi ($x$ $A$) $B$)}, \texttt{(lam ($x$) $t$)}, \texttt{(app $f$ $a$)}, \texttt{(sigma ($x$ $A$) $B$)}, \texttt{(pair $a$ $b$)}, \texttt{(fst $p$)}, \texttt{(snd $p$)} and \texttt{(ann $t$ $A$)}. The binder of a $\Pi$- or $\Sigma$-form is a list \texttt{($x$ $A$)}, or \texttt{($x$)} when the type is supplied by a later annotation.

The second group holds the small types of the core. Booleans are \texttt{Bool}, \texttt{true} and \texttt{false}, with \texttt{(bool-elim ($x$) $M$ $y$ $n$ $b$)}; the natural numbers are \texttt{Nat}, \texttt{zero} and \texttt{(suc $n$)}, with \texttt{(nat-elim ($x$) $M$ $z$ $s$ $n$)}; the two-point type is \texttt{Two}, with the endpoints \texttt{two0} and \texttt{two1} and the eliminator \texttt{(two-elim ($x$) $M$ $a$ $b$ $u$)}; the empty type is \texttt{Empty}, with the eliminator \texttt{(empty-elim $A$ $p$)}, and \texttt{(le $u$ $v$)} is the linear order on \texttt{Two} that the directed interval uses.

The third group holds the interval. Dimensions are \texttt{d0}, \texttt{d1}, the variables bound by the binders \texttt{($i$)} of paths and their iterates, and the connections \texttt{(dand $r$ $s$)}, \texttt{(dor $r$ $s$)} and \texttt{(dnot $r$)}. A path is \texttt{(path ($i$) $A$ $a$ $b$)} with \texttt{(plam ($i$) $t$)} and \texttt{(papp $p$ $r$)}. Faces are \texttt{(top)}, \texttt{(bot)}, \texttt{(eq $r$ 0)}, \texttt{(eq $r$ 1)}, and the connectives \texttt{(and $\varphi$ $\psi$)}, \texttt{(or $\varphi$ $\psi$)} and \texttt{(not $\varphi$)}.

The fourth group holds composition and the universe. A composition is \texttt{(comp ($i$) $A$ $b$ $w$)}, a homogeneous composition \texttt{(hcomp $A$ $b$ $w$)}, a filling \texttt{(fill $i$ $A$ $b$ $w$)}, a binary system \texttt{(system $a$ $b$ $\varphi$)} and a transport \texttt{(transp $i$ $A$ $b$)} or, from a chosen starting point, \texttt{(transp ($i$) $A$ $r$ $b$)}. The universe contributes \texttt{(glue-type $\varphi$ $T$ $A$ $e$)}, \texttt{(glue $\varphi$ $t$ $a$)}, \texttt{(unglue $g$)} and the pair former for an equivalence, \texttt{(equiv $f$ $g$)}.

The fifth group holds the directed regime. A type of arrows is \texttt{(hom $A$ $x$ $y$)}, with \texttt{(hom-lam ($i$) $t$)} and \texttt{(hom-app $h$ $r$)}; the points of the directed interval are \texttt{(vertex $r$)}. The shape layer is written \texttt{(ext ($i$ $j$) $\varphi$ $A$ $w$)} for the extension type, \texttt{(ext-lam ($i$ $j$) $t$)} and \texttt{(ext-app $f$ $r$ $s$)}; the type of text is \texttt{(text ($t\ldots$) $\varphi$ $A$ $w$)} with \texttt{(text-lam ($t$) $u$)} and \texttt{(text-app $f$ $a\ldots$)}. Tope disjunction has the eliminator \texttt{(rec-or $\varphi$ $\psi$ $a$ $b$)} and its shape analogue \texttt{(srec-or $\varphi$ $\psi$ $a$ $b$)}; a heterogeneous transport is \texttt{(htrans ($i$) $A$ $\varphi$ $b$)}. The topes themselves are \texttt{(tope-top)}, \texttt{(tope-bot)}, \texttt{(tope-le $u$ $v$)}, \texttt{(tope-and $\varphi$ $\psi$)} and \texttt{(tope-or $\varphi$ $\psi$)}.

The sixth group holds the constructors and the eliminators of data, whose forms were given in \Cref{sec:declarations}. The groups are closed: the reader recognises exactly these heads, and an unknown head is reported with its name rather than read as an application of a variable of that name.

\raggedbottom
\subsection{A library file}\label{sec:excerpt}
The excerpt below is quoted without change from the univalence library, which is also the first part of the library of propositional extensionality. It defines equivalences and then proves that being contractible is a proposition, and it shows the density that the grammar produces in practice: each definition states a type and a term, binders are explicit, and the faces of a composition are listed one wall at a time.
\par\vspace{2pt}\noindent\begin{minipage}{\textwidth}
\fontsize{7.5}{9}\selectfont
\begin{verbatim}
(def Equiv (pi (A (U 0)) (pi (B (U 0)) (U 0)))
  (lam (A) (lam (B) (sigma (f (pi (x A) B)) (is-equiv A B f)))))
(def is-prop-is-contr (pi (A (U 0)) (is-prop (is-contr A)))
  (lam (A) (lam (u) (lam (v)
    (plam (j)
      (pair (papp (app (snd u) (fst v)) j)
        (lam (y) (plam (i)
          (comp (k) A (fst u)
            (wall (eq i 0) (papp (app (snd u) (papp (app (snd u) (fst v)) j)) k)
            (wall (eq i 1) (papp (app (snd u) y) k)
            (wall (eq j 0) (papp (app (snd u) (papp (app (snd u) y) i)) k)
            (wall (eq j 1) (papp (app (snd u) (papp (app (snd v) y) i)) k)
            [])))))))))))))
\end{verbatim}
\end{minipage}\par\vspace{2pt}

The excerpt uses three of the six groups of \Cref{sec:terms} and none of the declaration classes. A library of toposes uses the class forms and the directed group; the files of \Cref{sec:cases} combine all six, and the largest of them states its objects over the nine skeletons of \Cref{tab:classes}.

\flushbottom
\subsection{A library base}\label{sec:libbase}
The grammar is not written for the files of this system alone. The nine classes and the six groups of terms are the vocabulary in which a shared base of higher geometry can be written and distributed as files, in the way that a proof assistant distributes a standard library; we call the intended base \emph{higherlib}, and the libraries of \Cref{sec:cases} form its first part. A base of that size depends on one property of the grammar in particular. Elaboration is syntax-directed. A form is read by its head, and binders, universe levels and the faces of a composition are written in the text; no step of elaboration has to search for an assignment of implicit arguments or of instances. The writer pays for this: a term states what a system with inference would supply, and the excerpt above shows the price in full. In exchange, elaboration is syntax-directed at every step, and a tool that proposes terms, such as the tactic engine of \Cref{sec:search}, has a grammar to generate against and a checker that decides each candidate without a search of its own. The combinatorial cost that constrains elaboration in systems whose implicit arguments and instances are found by unification has no counterpart in this design, because there is nothing to infer; the cost that remains is the search for a proof, which the architecture places outside the kernel and outside acceptance.

Whether a base of this kind can be maintained at the scale of the existing libraries of higher geometry is a question that the system opens and does not answer. The paper establishes that the language elaborates to core terms, that the kernel decides those terms, and that the libraries of \Cref{sec:cases} are written in it; the growth of a community around the base is a matter for later work.

\subsection{Elaboration and the kernel boundary}\label{sec:elab}
The front end elaborates a file, read as in \Cref{sec:forms}, to a package in the format of \Cref{sec:format}: a stream of core nodes in which every child precedes its parent, followed by the declarations that name them. Name resolution, the expansion of classes, the construction of constructor terms and the insertion of annotations all happen here, and all of it is untrusted. The kernel decodes the package, checks each declaration against the snapshot built so far and accepts none on the authority of the front end.

The contract has four parts. First, an accepted package replays from the empty snapshot, and a cold replay is the measure of acceptance used throughout the paper, and the one on which the tests of \Cref{sec:trust} are based. Second, an obligation of a class becomes an opaque declaration, so a library that leaves a field open discloses a name and a type in the package and in the obligation listing, and the kernel treats that name as an assumption of the library, not of the theory. Third, the diagnostics of the front end, an unbound name, an unknown form, a malformed binder or a list nested too deeply, are messages about the file; they are not answers of the kernel and they can never accompany an accepted package. Fourth, the elaboration of a file is deterministic, and the package and its hash depend on the file alone, not on the order in which the driver schedules its blocks.

The surface language carries the same division as the architecture. What a library means is fixed by its expansion into core terms; whether it is correct is decided by the kernel; and the vocabulary in which the libraries are written, from the category of \Cref{sec:declarations} to the compositions of \Cref{sec:cases}, costs the trusted base nothing.

\section{Implementation}\label{sec:impl}

The kernel is a Rust library of \factTcbModules{} modules. Three mechanisms carry the design: an arena that makes syntactic equality a comparison of handles, typed spines that make conversion type-directed, and a face lattice held in machine words. This section describes them together with the package format and its snapshots, the order in which a declaration is checked, and the budgets that bound every resource.

\subsection{Terms: an arena with interning}
Every core term is a node of one arena, consisting of a tag and up to four fields of 32 bits, with no pointers; a term is a 32-bit handle into the arena. Construction is by interning, so two terms built from the same tag and fields are the same handle, and equality of handles is a constant-time test that decides syntactic equality. The arena is append-only, and no operation removes a node. The checker therefore owns it exclusively and needs no locks, and the number of nodes at the end of a replay is also the largest number during it; the benchmark of \Cref{sec:eval} uses this number as its measure of memory. The measure is the arena size, not the resident memory of the process: values, closures and the evaluation caches live outside the arena and are not counted.

Binding is by de Bruijn indices for ordinary variables and by separate indices for dimensions, so the two kinds of variable never meet in a substitution. A child index is always smaller than its parent's, which makes every term a directed acyclic graph in topological order and lets the decoder verify well-formedness in one pass (\rn{Pkg-Order}, \rn{Scope-Index}). Shifting and substitution rebuild terms through the same interning, so they preserve sharing.

Equality of handles is the first rule of conversion (\rn{Conv-Handle}), and it is the only property of handles that counts as evidence. Two terms with different handles may be convertible, and a difference in hash value or in structure is never by itself a reason to reject (\rn{Conv-Hash}). A hash-based shortcut that answers \emph{no} would reject convertible terms, and that would be a defect, since the rules accept those terms.

\subsection{Values, typed spines and read-back}
Terms are evaluated by normalization by evaluation~\cite{BS}. Values are closures over environments, and a neutral value is a head, a variable or a global declaration, with a \emph{spine} of eliminations. The spine is typed: a neutral value records its type, and the type of each application or projection result is recorded with it. This is what makes $\eta$ for $\Pi$, $\Sigma$, paths and extension types decidable by conversion: two neutral terms at a function type are compared by applying both to a fresh variable at the recorded domain, and the endpoint conversions $p\,0 \conv a$ of a neutral path use the recorded type (\rn{Neutral-Type}). A composition at a neutral family is a pending head whose eliminations are again neutral (\rn{Neutral-Comp}).

Restricting a value to a dimension endpoint and reading a value back into a term are expensive when sub-values are shared, because a naive traversal visits a shared sub-value once per path to it. Both are memoized, with the address of the source value and the level as key, and the table keeps the value alive (\rn{Memo-Hash}). Memoization changes the cost and not the result: the outputs of all example libraries are byte-identical with and without it. The tables hold $2^{\factRsMemoExp}$ entries each and are cleared when full. The keys are addresses and levels that the kernel itself produces and that a package cannot choose, so a collision-resistant hash is not needed. Rule \rn{Memo-Hash} therefore uses a multiplicative hasher in place of the default hasher of the standard library, and constant values ($\mathsf{U}$, $\Bool$, $\true$, $\false$, $\N$, zero) bypass the table. \Cref{sec:regression} reports the regression that made this change necessary.

Reading a proof body back into a normal form is itself budgeted. A full read-back uses at most \factRsReadbackSteps{} steps. When this limit is exceeded, or the depth limit is reached, the body is read back with earlier declarations as atoms and only its own redexes reduced (\rn{Readback}). If that also fails, a read-back without limits is run, so that a package accepted by the rule set is never rejected for the size of its normal form.

\subsection{The face lattice in machine words}
A dimension term is a set of clauses, each a set of literals, in canonical disjunctive normal form with absorption; the free De Morgan algebra is the free bounded distributive lattice on the literals $x$ and $\neg x$, and its normal form is an antichain of clauses. A face is a set of branches. A branch is a pair of bit sets, the variables constrained to $0$ and the variables constrained to $1$, together with a sorted list of order edges for the directed regime. Bit sets have a single-word fast path: a set of at most 64 variables is one machine word, and larger sets are vectors of words.

On this representation conjunction, disjunction and the restriction to an endpoint are word operations. A branch with a variable in both sets is contradictory and is dropped. The implication $\varphi \Rightarrow \psi$ holds when every branch of $\varphi$ implies some branch of $\psi$ (\rn{Face-Imp}), and the quantification $\forall i.\,\varphi$ drops the branches that constrain $i$ (\rn{Face-Forall}). Disjunction keeps the more general branch when one branch implies another: $(i=0) \vee ((i=0) \wedge (j=1))$ normalizes to $(i=0)$. An earlier version of this absorption kept the more specific branch, so that the same formula became $(i=0) \wedge (j=1)$ and the face shrank. The error went unnoticed because no formula in the semantic test set had a disjunct that implies another; it is the second defect reported in \Cref{sec:gl4}. The order solver computes the transitive closure of the order edges over at most 62 free coordinates with one row of 64 bits per coordinate (\rn{Order-Width}).

\subsection{The package format and snapshots}\label{sec:format}
A package is the unit that crosses the trust boundary; its byte layout is given in \Appref{app:format}. It begins with the magic bytes \code{HYTT}, a format version ($\factFormatVersion$), a rule-set version, and the counts of nodes and declarations. The nodes follow, each a tag byte and its fields in little-endian words, and then the declarations, each a name, a type root and a body root; an opaque declaration has a type and no body. The decoder rejects, with \rn{Pkg-Decode}, a wrong magic number or version, counts above the budgets, an unknown tag, a wrong field count, a forward child reference, a name that is not UTF-8, a truncated field, trailing bytes and a root outside the node table, all as an invalid encoding and before any term is evaluated. The empty package is valid.

A snapshot is the arena together with the checked declarations. \texttt{Snapshot::append} decodes a package into a \emph{copy} of the snapshot and checks its declarations in order against the prefix built so far; on any failure the copy is dropped and the caller keeps the snapshot it had. \texttt{replay} is \texttt{append} on the empty snapshot, which is what we call a cold check; incremental checking and the probing of candidates by the search layer use \texttt{append} on an existing snapshot, so a candidate costs the check of one declaration and nothing else.

\paragraph*{Answers.}
A call returns one of three things. It is \emph{accepted}, with the new snapshot; or \emph{rejected}, with kind invalid encoding, ill-scoped or ill-typed and a rule number; or \emph{undecided}, with kind inconclusive (no rule covers the case) or resource limit (a budget ran out) and a rule number. A sixth kind, an internal fault, is returned if a kernel invariant is found to be broken. It indicates a defect of the kernel, and the front end and the driver treat it as a failure to accept.

\subsection{Checking a declaration}
A declaration is checked in four steps. The type is checked to be a type, in the empty context extended by the declarations already accepted. The body is checked against the value of the type, or, for an opaque declaration, not at all. The body is then evaluated and read back into its normal form, which is stored with the declaration, and the declaration is added to the snapshot. Later declarations refer to it by its index. A declaration that introduces a higher inductive type takes a separate path, on which the constructor table is checked against the rules \rn{Hit-Bdry} and \rn{Hit-Pos} before the type former is added. Every step either succeeds or returns one of the failures above, and a package that fails leaves the previous snapshot in place, because \texttt{append} works on a copy.

\subsection{Budgets}
Every resource has a limit (\rn{Budget}), and exhausting one is an answer and not a crash: evaluation steps ($\factRsSteps$), arena nodes ($\factRsNodes$), declarations ($\factRsDecls$), package bytes ($\factRsBytesMiB$~MiB), recursion depth ($\factRsDepth$), face branches ($\factRsBranches$) and literals per clause ($\factRsLiterals$), and face-solver steps with their own budget. The recursion limit is the one that needs a contract from the caller: the checker needs a stack of at least $\factRsStackMiB$~MiB, and the command-line program and the driver's workers run the checker on threads with an explicit larger stack. A test confirms the contract: a term nested $60$ levels deep is accepted, and terms nested $180$ and $250$ levels deep receive the resource-limit answer. Before the change, the debug build of the program overflowed its stack at about $180$ levels. Limits are values of a \texttt{Limits} structure, so a caller who receives the undecided answer may raise one and retry, and the earlier snapshot is still valid.

The budgets serve three purposes. They make an answer independent of the machine: the limits count steps and nodes and not seconds, so a package that exhausts one is answered in the same way on a slower or a faster host. They bound the work that a hostile package can cause before an answer is returned. And they make a failure reproducible: the same package under the same limits receives the same answer, so a rejected candidate can be replayed and examined.

\section{The trust argument}\label{sec:trust}

This section argues for a limited claim: the trusted part is small, it has no dependencies, and it has been exposed to tests designed to fail on a defective kernel. The argument is not a proof of correctness, and \Cref{sec:limits} states what is missing from it.

\subsection{The trusted base and the threat model}
The trusted base is the kernel crate together with the Rust compiler and standard library used to build it. The kernel has no dependencies and forbids unsafe code. It performs no input or output, starts no thread and keeps no global state. The kernel has \factTcbModules{} modules and \factTcbLines{} non-blank, non-comment lines of Rust, which separate the arena, the face lattice, values and conversion, checking, package decoding, the Kan constructions, higher inductive types and the directed layer (\Cref{sec:impl}). The display code of the kernel is not on the accepting path and is not counted.

The front end, the driver, the tactic engine, the accelerators, the command line, the tool server, the build scripts and the tests are not trusted. The output of the front end is replayed by the kernel. The GPU backend is a separate workspace that is never linked into the checker.

The kernel is exposed to three kinds of input. A package may be an arbitrary sequence of bytes, and the decoder must answer every malformation with an invalid-encoding failure, without a panic and without allocating beyond its budgets. A package may be well formed and its terms hostile, and the checker must answer with one of the failures of \Cref{sec:impl}, must not exhaust the stack, and must not guess where no rule applies. Finally a package may be expensive to check, and then every budget turns exhaustion into an answer and leaves the snapshot unchanged. The kernel may not read files, start threads, reach the network, read the environment or trust a cache or a handle given by its caller.

\subsection{The rule catalogue}
The rules of the kernel are collected in a catalogue of \factRules{} rules in \factRuleFamilies{} areas (\Cref{tab:rules}). Each rule has a statement, the function that implements it and the tests that exercise it, and a failure of the kernel names the rule that was violated. The rules that the text cites carry names, and \Appref{app:rules} lists them with their statements. Of the \factRules{} rules, \factRulesImpl{} are implemented, \factRulesPartial{} in part, and \factRulesPolicy{} state a policy and not a computation. A mechanical check confirms that every implemented rule has an implementing function and a test. The two policy rules have a function and no test, since each states an absence: that a difference in hash is no evidence of inequality (\rn{Conv-Hash}), and that an internal invariant is guarded. A partial rule is one whose statement is wider than its implementation. Of the three, one is conditional on an axiom that the libraries disclose (\Cref{sec:cases}).

\begin{table}[t]
\centering\small
\begin{tabular*}{\textwidth}{@{}l @{\extracolsep{\fill}} r@{}}\toprule
Area & Rules\\\midrule
Package format & 11\\
Scoping and separation & 5\\
Typing & 27\\
Conversion & 19\\
Face and dimension terms & 11\\
Directed order & 7\\
Resource budgets & 9\\
Internal consistency & 1\\
Composition in Glue and the universe & 10\\
Extension types and shapes & 12\\
Directed-category statements & 8\\
Declarations & 6\\
Composition side conditions & 2\\
Higher inductive types & 5\\
\midrule Total & 133\\\bottomrule\end{tabular*}

\caption{The rule catalogue, by area.}\label{tab:rules}
\end{table}

\subsection{Tests designed to fail}
The suite has \factTests{} tests in \factSuites{} suites, all of which pass, and the \factExamples{} example libraries are checked from the empty snapshot in \factExamplesSec{} seconds altogether. Three kinds of test aim to expose an unsound or crashing kernel.

\paragraph*{Mutation of proofs.} The proof of univalence for two-sided $\ua$ is a long term built from explicit compositions. We tried three mutations of it: breaking a wall of the filling cube, replacing the centre of contraction, and exchanging the two sided inverses. The kernel rejects each, by \rn{Comp-Base}, \rn{Path-Ends} and \rn{Conv-Pi} respectively.

\paragraph*{Malformed input.} A test of the front end generates forms from $\factFuzzHeads$ keywords, with $0$ to $6$ operands of $\factFuzzLeaves$ shapes in $\factFuzzPlaces$ syntactic positions, which gives \factFuzzForms{} forms. It adds \factFuzzRandom{} random forms and a few boundary cases, such as a hundred thousand open parentheses. A form that compiles is also replayed by the kernel, and the requirement is that nothing panics. An earlier version of the front end panicked on \factFuzzBeforeKeyword{} of the keyword forms and on \factFuzzBeforeRandom{} of the random forms, and the boundary group overflowed its stack. The present version has no panic, and its parser has a nesting limit equal to the depth limit of the kernel.

\paragraph*{Malformed bytes.} Packages that are truncated, carry an unknown tag or version, contain invalid UTF-8 or have trailing bytes are rejected as invalid encodings, without a panic and without an allocation above the budgets.

\subsection{A defect in the side conditions of composition}\label{sec:gl4}
A defect that the tests above had not revealed came to light when we compared an earlier version of the checker with the statement of composition in~\cite{CCHM}. That version enforced the three premises of \Cref{sec:calculus} only in part: the independence of the faces from the composition dimension and the overlap condition not at all, and the agreement of the walls with the base only when the face implied $i = 0$. It accepted three terms, each of which made $\true \conv \false$ derivable:
\begin{enumerate}[label=(\roman*),leftmargin=2.2em,itemsep=1pt]
\item $\comp^i\,\Bool\,[(i=1)\wedge(j=0) \mapsto \true,\ (i=1)\wedge(j=1) \mapsto \false]\ \true$, of type $\Path\,\Bool\,\true\,\false$, whose faces mention the composition dimension;
\item $\comp^i\,\Bool\,[j=0 \mapsto \true,\ j=1 \mapsto \false]\ \true$, of the same type, whose wall at $j=1$ leaves the base;
\item a composition with two walls on the same face that take different values.
\end{enumerate}
A unit test of that version even asserted that $\hcomp\,\Bool\,\false\,[i=1 \mapsto \true]$ has type $\Path\,\Bool\,\false\,\true$ and expected it to pass. The present checker enforces the three premises (\rn{Comp-Face}, \rn{Comp-Base}, \rn{Comp-Overlap}) and runs the composition rule again on restricted pending values (\rn{Comp-Restrict}). Fifteen example libraries used a form of path concatenation whose second wall started from the wrong end, and were rewritten to the standard form with their types and endpoints unchanged. Testing the correction exposed a second defect, in the absorption direction of the face solver (\Cref{sec:impl}); a semantic test with disjuncts that imply one another now covers it, and reversing the direction makes that test fail. The episode shows that a kernel which passes all of its own tests can still contain a defect of this kind, and it fixes the direction in which the kernel is checked: against the published statements of its rules, and not only against its own examples.

\subsection{Comparison with Cubical Agda and Rzk}\label{sec:cross}
We posed the statements of the case studies to Cubical Agda 2.8.0 with the cubical library 0.9, and the negative cases of the previous subsection to Agda and to the kernel. The directed regime was compared with Rzk 0.11.4 on a smaller scale. \Appref{app:artifacts} lists the material and \Cref{tab:cross} summarizes them.

\begin{table}[t]
\centering\small
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}p{26mm} >{\raggedright\arraybackslash}p{26mm}@{}}
\toprule
Statement or term & Hyperion-TT & Reference system\\
\midrule
$\Sigma\,(u : \Equiv\,A\,B \to A = B).\ \forall P.\ \isContr\,(\Sigma\,e.\ u\,e = P)$ & accepted & Agda accepts\\
propositional extensionality for propositions & accepted & Agda accepts\\
$\transport\,(\ua\,\kw{not})\,\true \conv \false$ and its converse, by reflexivity & accepted & Agda accepts\\
circle covering: $\transport\,(\kw{code}\ \kw{loop})\,\true \conv \false$ & accepted & Agda accepts\\
$\uabeta$ as a path, for variable $e$ and $x$ & accepted & Agda accepts\\
terms (ii) and (iii) of \Cref{sec:gl4}, and the $\hcomp$ case & rejected (\rn{Comp-Base}) & Agda rejects\\
an arrow relabelled in the wrong direction & rejected (\rn{Hom-Ends}) & Rzk rejects\\
the Segal condition and composition of arrows & stated in the directed libraries & Rzk accepts six definitions\\
$\uabeta$ as a definitional equation, for variable $e$ and $x$ & accepted & Agda rejects\\
\bottomrule
\end{tabularx}
\caption{Cross-checks. Agda was given its own formulation of each statement, of the same shape. The last line records a difference, not a confirmation.}\label{tab:cross}
\end{table}

Five positive statements agree. Of the negative terms, the three that can be written in Agda, namely (ii), (iii) and the $\hcomp$ case, are rejected by both systems. Term (i) cannot be written in Agda, whose composition faces lie outside the dimension binder, so it gives no comparison. Two further differences should be recorded. Agda's equivalence is a record without eta, so the library's structure is related to ours by a lemma and not by conversion. And the open instance of definitional $\uabeta$ is accepted by the kernel and rejected by Agda (\Cref{sec:uabeta}). The associativity of Segal composition was not reproduced in Rzk, for which we have no library of that result, and it therefore rests on the kernel alone. The agreement of the three systems on these statements is not independent evidence of the soundness of the kernel, since the cases on which they agree are cases that the kernel was already known to decide correctly.

\subsection{Boundaries of the argument}
The kernel depends on the compiler, the standard library and the platform, and it has been run only on Windows on x86-64 (\Cref{sec:limits}). No part of it has been verified in a proof assistant. A reader who wishes to audit it can read the \factTcbLines{} lines against the rule catalogue, replay the libraries from the empty snapshot as described in \Appref{app:artifacts}, and try the rejected cases above.

\section{Case studies}\label{sec:cases}

Each case study is a library in the surface syntax, compiled to a package and replayed by the kernel from the empty snapshot. The six libraries of \Cref{tab:cases} declare no axiom, and the number of declarations is that of the library, counted from its replay. Every statement in the table is a known result; the libraries contribute no new theorem, and their purpose is to show what the kernel checks from its own definitions.

\begin{table}[t]
\centering\small
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}X r@{}}\toprule
Statement & Declarations\\\midrule
Univalence: $\Sigma (u : \Equiv\,A\,B \to A = B).\ \isEquiv\,u$, witnessed by $\ua$ & 44\\
$\pathToEquiv\,(\ua\,e) = e$ as a whole path; transport along $\ua$ computes & 22\\
Higher inductive types: $S^1$, suspension, pushout, torus, set quotient & 31\\
Propositional extensionality, for $\mathsf{hProp}$ & 28\\
Associativity of Segal composition, in the shape layer & 24\\
Composition in the universe with several walls & 5\\
\bottomrule\end{tabularx}

\caption{The six libraries without axioms, and the number of declarations in each.}\label{tab:cases}
\end{table}

\subsection{Univalence}
The two-sided form of $\ua$ is $\Glue\,[(i=0) \mapsto (A,e),\ (i=1) \mapsto (B,\mathsf{id})]\,B$. The library proves four things in order. First, $\ua$ of the identity equivalence is reflexivity, by the face rules and by conversion through a face split (\rn{Face-Canon}, \rn{Conv-Split}). Second, $\ua\,(\pathToEquiv\,P) = P$ for every path $P$ in the universe, by induction on paths, with a $J$ eliminator built from transport. Third, a map with a two-sided inverse has contractible fibres; this is the lemma of Cubical Agda in which any two points of a fibre are joined by a square written as explicit compositions. Fourth, every fibre of $\ua$ is contractible, which is the statement $\Pi\,A\,B\,(P : A = B).\ \isContr\,(\Sigma\,(e : \Equiv\,A\,B).\ \ua\,e = P)$ and, with $\ua$ as witness, gives a term of type $\Sigma\,(u : \Equiv\,A\,B \to A = B).\ \isEquiv\,u$. The universe is not cumulative: $\Equiv\,A\,B$ lives in $\mathsf{U}(0)$ and the path type in the universe in $\mathsf{U}(1)$, so contractibility of the fibres is stated at the higher level. The explicit compositions in the square lemma are produced by a generator, because a composition in the face of a nested composition requires compound dimensions to be expanded into formulas over variables.

A second library proves $\pathToEquiv\,(\ua\,e) = e$ as an equality of paths, again without axioms. It uses four results that are theorems of the library: being contractible is a proposition, which is a four-sided composition at a neutral type; being an equivalence is a proposition; two equivalences with equal underlying functions are equal; and the identity is an equivalence. Transport along $\ua\,e$ computes (\Cref{sec:uabeta}). The statement of $\uabeta$ in the library is the following declaration, in the surface syntax.

\par\vspace{2pt}\noindent\begin{minipage}{\textwidth}
\fontsize{8.5}{10.2}\selectfont
\begin{verbatim}
(def ua-beta
  (pi (A (U 0)) (pi (B (U 0)) (pi (e (Equiv A B)) (pi (x A)
    (path (k) B (transport A B (ua A B e) x) (app (fst e) x))))))
  (lam (A) (lam (B) (lam (e) (lam (x) (plam (k) (app (fst e) x)))))))
\end{verbatim}
\end{minipage}\par\vspace{2pt}

The proof term is the constant path at $(\kw{fst}\,e)\,x$, which has the stated type only because the two endpoints are convertible by the rule of \Cref{sec:uabeta}. The univalence libraries therefore depend on that rule, and with it switched off the kernel rejects this declaration. The closed instances, such as $\transport\,(\ua\,\kw{not})\,\true \conv \false$, are the ones on which the kernel and Cubical Agda agree.

\subsection{Higher inductive types}
The library declares the circle, the suspension, the pushout, the torus and the set quotient by constructor tables, with their eliminators. Several computations hold by reflexivity. Transport in the universal cover of the circle gives $\transport\,(\kw{code}\ \kw{loop})\,\true \conv \false$. The identity function on the circle, applied to $\kw{loop}\cdot\kw{loop}$, is read through the formal $\hcomp$. Transport of the propositional truncation along $\ua\,\kw{not}$ is correct, including the correction for the path constructor. The endpoints of the path constructor of the pushout, which contain function applications, are as expected. The map from the torus to the product of two circles has a two-dimensional constructor whose boundary consists of earlier constructors. The soundness constructor of a set quotient behaves as stated. Constructor tables outside the instance of \Cref{sec:hits}, such as a torus written with a composition in its boundary, are not accepted.

\subsection{Propositional extensionality}
For two propositions $P, Q$ with maps in both directions, the library constructs the path $P = Q$ in the universe as a $\Glue$ along the equivalence determined by the maps. The equivalence needs every fibre of a map between propositions to be contractible. The centre is the image of the point under the other map, and any two points of a fibre are equal, because a proposition is a set and the paths in a proposition form a proposition. The library proves this as a theorem and states the result in the universe of propositions as well; no axiom is involved.

\subsection{Segal associativity}
Riehl and Shulman~\cite{RS} prove that composition in a Segal type is associative. They pass from the Segal condition on $A$ to that on $A^{\Two}$ by a relative function extensionality axiom. In the kernel that axiom cannot be stated for the directed shapes of the extension types, because arrows are not elements of $\Pi\,(s : \Two).\,A$. We found both obstacles by writing the proof, and tests confirm them. In the shape layer of \Cref{sec:directed} the obstacles do not arise. The Segal condition passes to the function type by currying and by the contractibility of $\Pi$-types over contractible families. The two $2$-simplices that witness $(f\circ g)\circ h$ and $f \circ (g\circ h)$ are obtained from one square folded along the diagonal $i = t$, which needs only disjunction elimination on shape topes and an exchange of coordinates. Uniqueness of composition then gives the equation. No axiom is used.

\subsection{Composition in the universe with several walls}
The library on universe composition has five declarations. It forms the composition of a family of types along two walls with faces $\varphi_1, \varphi_2$, shows that the resulting type is a type, and states a transport along the merged equivalence. The type and the statement are accepted; the value of the transport remains a pending composition and is not computed to an element. \Cref{sec:limits} lists this as unfinished.

\subsection{Libraries of larger objects}
The remaining libraries use the shape layer and the category-theoretic library built on it. They contain a Segal-category skeleton with unit and associativity laws, functors and natural transformations, a Yoneda lemma, adjunctions as recorded data, products and pullbacks, a library of toposes with local squares, and the libraries that combine these into the examples named below. They have been examined less thoroughly than the six above, and their limits are as follows. The Koszul pair of $\mathbb{Q}[t]$ is recorded as a contractible pair, a differential with a section and two laws, and not as a chain complex over a polynomial ring, since $\mathbb{Q}[t]$ has no ring structure here. The atlas of $W \times \mathbb{P}^1$ is expressed by $\Bool$-valued sections at the level of presentations, with the gluing and the cocycle given as path data. The condensed example reaches profinite sites and the finite-covering condition and contains no theory of condensed sets or groups. In the dimension layer, the statement that the arrows of $\Two$ are not invertible, and the derived statement that $\Two$ is not discrete, rest on one disclosed axiom, which asserts that the type of arrows from $1$ to $0$ is empty; the rule catalogue marks the second as holding only conditionally. These are not axiom-free results. In the shape layer an arrow from $1$ to $0$ is an ordinary function, and there the discreteness statement is proved without an axiom, while the non-invertibility statement is not restated. Eleven of the \factExamples{} example libraries declare at least one opaque declaration, \factAxiomDecls{} in all, and each library discloses its own.

\section{Search outside the kernel}\label{sec:search}

The kernel decides and does not search. Machine assistance, as the term is used here, is a layer of search above the kernel, each of whose outputs is a candidate that the kernel rechecks. The layer is small, and what we claim for it is limited to what we measured.

\subsection{A tactic engine in the LCF style}
The tactic engine expands a \texttt{theorem} with a script into an ordinary definition. A hole is a metavariable that exists only in the engine; the kernel remains free of metavariables. Whenever a candidate term without holes is produced for a goal, the engine asks the kernel to check it, as a probe declaration appended to the snapshot of the library, which the kernel checks as one declaration and leaves the library snapshot untouched. A finished term is checked again as a declaration, and before any output is printed the whole file is replayed from the empty snapshot. A search that goes astray costs rejected probes and nothing more; it cannot lead the kernel to accept a wrong proof.

\begin{figure}[!ht]
\centering
\includegraphics[width=\textwidth]{fig/fig-search.pdf}
\caption{The path of a candidate. The accelerators narrow the candidates of the tactic engine, the kernel decides on every survivor, and the finished file is replayed from the empty snapshot.}\label{fig:search}
\end{figure}

\Cref{fig:search} shows the path of a candidate. The tactics comprise introduction, assumption, reflexivity, splitting of a $\Sigma$-goal and application by first-order matching, the combinators for choice, repetition and sequencing, and two tactics for cubical and directed goals. The tactic \texttt{kan} is modelled on the work of Dor\'e, Cavallo and M\"ortberg~\cite{DCM} on the automation of boundary filling. General Kan filling is undecidable, so the tactic searches a small space and sends every candidate to the kernel. The space is a degenerate filler; a square $\lambda j\,i.\,h\,r(i,j)$ in which $r$ ranges over $14$ De Morgan terms in $i$ and $j$ and $h$ over the path hypotheses; and a walk through the graph whose edges are the path hypotheses and their reverses, of bounded length, joined by the standard composition. The tactic \texttt{segal} composes arrows of a Segal type along a walk with the library's composition and its Segal witness. A sample file of scripts solves goals such as the symmetry of a path, the concatenation of three paths one of them reversed, and the connection squares $\lambda j\,i.\,p(i\wedge j)$ and $\lambda j\,i.\,p(i\vee j)$, with between $1$ and $12$ kernel probes per goal. The engine performs no higher-order unification, does not search through layered $\hcomp$ constructions, and accepts goals with ordinary hypotheses only.

\subsection{Filtering candidates in the free De Morgan algebra}
The elements of the free De Morgan algebra on $n$ dimensions are the antichains of clauses over the $2n$ literals, and their number is the Dedekind number $M(2n)$, which is $\factDedekindOne$ for $n=1$ and $\factDedekindTwo$ for $n=2$. An element can be evaluated at the $2^n$ corners of the cube, and for $2^n \le 64$ the result is one word, its corner truth table. A requirement that an element take given values at given corners is then a masked comparison of words, $((t \oplus v) \,\&\, m) = 0$. Corner evaluation is a homomorphism into $\{0,1\}$, so the condition is necessary; it is not sufficient, since $i \wedge \neg i$ and $0$ agree at every corner and are different elements. The filter therefore only discards, and the kernel decides the survivors. The \texttt{kan} tactic uses it to prune the squares it tries: the corner values are computed from the four corners of the goal and the hypothesis, and the filter selects the elements of the $\factDedekindTwo$ that match.

The accelerators have two parts. The first is a crate with no dependencies and no unsafe code, which offers a scalar reference, a lane-wise version on eight words at a time that the compiler turns into SSE2 vector instructions, a multithreaded version, and an automatic choice between the last two. The second is a separate workspace with a compute shader, run through wgpu, that tests $32$ tables per invocation and writes one word of a bitmap; it can be used one-shot or with the tables resident on the device. The kernel is not changed by any of them and the rule-set version is the same. Correctness is established by agreement with the scalar reference. The scalar, lane-wise, threaded and automatic versions agree on every one of $0$ to $4{,}099$ random tables with four kinds of constraint, and the automatic version also beyond its switching size. The shader agrees, in both modes, for every table count from $1$ to $1{,}048{,}583$, with several constraints, including a full 64-bit mask, and on the instance of $\factDedekindTwo$ elements; the benchmark program checks agreement before it times each row. The check of the GPU runs only on machines with a GPU.

\subsection{Measurements}
\Cref{tab:accel} gives median times in microseconds on a machine with $20$ hardware threads and an NVIDIA RTX A2000 laptop GPU with the Vulkan backend, in an optimized build, on random tables with four fixed corners, of which about one sixteenth are kept.

\begin{table}[t]
\centering\small
\begin{tabular*}{\textwidth}{@{}r @{\extracolsep{\fill}} r r r r r r r r@{}}\toprule
Tables & Kept & Scalar & Lanes & Threads & Auto & GPU & Resident & Upload\\\midrule
$2^{16}$ & 4{,}188 & 64 & 48 & 2{,}594 & 43 & 272 & 99 & 138\\
$2^{20}$ & 66{,}023 & 920 & 823 & 2{,}759 & 921 & 4{,}254 & 530 & 3{,}434\\
$2^{22}$ & 261{,}742 & 4{,}596 & 4{,}050 & 3{,}419 & 3{,}455 & 23{,}760 & 1{,}915 & 19{,}948\\
$2^{24}$ & 1{,}048{,}044 & 19{,}108 & 18{,}446 & 7{,}518 & 7{,}067 & 99{,}433 & 8{,}252 & 83{,}698\\
\bottomrule\end{tabular*}

\caption{Median times in microseconds to filter a number of random corner tables. Scalar, Lanes, Threads and Auto are on the CPU; GPU is one-shot including the upload; Resident is with the tables already on the device; Upload is the upload alone.}\label{tab:accel}
\end{table}

The lane-wise loop takes between 4 and 33 percent less time than the scalar one, depending on size, and at the largest size the two are close, which indicates that the compiler vectorizes the scalar loop as well; the lane-wise version makes the vectorization explicit. Threads pay a start-up cost that dominates small sizes and win from $2^{22}$ tables on, and the automatic version, which chooses between the two by size, is within 12 percent of the better of them in every row. The one-shot GPU is the slowest in every row, and most of its time is the upload shown in the last column: the work per table is one exclusive-or and one conjunction, which is too little to pay for the transfer. With the tables resident, the GPU takes $\factAccelResident$ microseconds against $\factAccelLanes$ for the lane-wise CPU version at $2^{20}$ tables, and at $2^{24}$ tables it takes $\factAccelResidentBig$ against $\factAccelThreadsBig$ microseconds for the multithreaded version, which it does not beat; at $2^{22}$ it is ahead of threads, $\factAccelResidentMid$ against $\factAccelThreadsMid$. The conclusion is therefore a limited one. For this filter and on this machine, the GPU has an advantage over a single CPU thread, and only when the data are already on the device. The current search spaces have $\factDedekindTwo$ elements, which one thread filters in microseconds, so the accelerators do not yet help the tactic. They are in place for larger spaces, such as more dimensions and restricted shapes, and for many goals posed over one space of candidates.

\section{Evaluation}\label{sec:eval}

This section reports the speed of the kernel on a fixed benchmark, the protocol that makes the report repeatable, and a case in which the protocol exposed a regression that the unit tests had missed. The kernel is not compared with any other system.

\subsection{Protocol}
The benchmark has four generators of synthetic packages and three sizes. In the \emph{shared} family each declaration applies the identity function to the previous declaration, so the declarations form a chain of dependencies. The \emph{paths} family consists of constant paths in $\Bool$, the \emph{comps} family of compositions in $\Bool$ with one wall on the top face, and in the \emph{independent} family every declaration depends only on one common definition of the identity function. The sizes are $256$, $512$ and $1024$ declarations; they double, and they are large enough that a single run lasts well above a millisecond, below which the timer noise is comparable to the effect sought. Each cell is run $5$ times as warm-up and then $30$ times, after one complete round that is discarded, so that every measurement is taken in the same warm state. A cell reports the median (P50) and the 95th percentile (P95) of the time of a cold replay of the package, the number of arena nodes at the end, and the number of declarations.

A run is compared with a stored reference table by a regression criterion. A cell fails if its P50 or its node count exceeds the reference by more than $\factBenchGate\%$ and also by more than an absolute noise floor, which is $\factBenchNoise$ microseconds for time and zero for nodes; a cell with no reference also fails. If the first round fails, the round is repeated once and the second result decides. The node count is the size of the arena. Because the arena only grows, the size at the end of a replay is its peak, so the measure is a peak of arena nodes and \emph{not} of resident memory. To check that the criterion detects what it should, we simulated a degradation of $20\%$ by multiplying the reference by $0.8$; the criterion failed in both rounds and named the rows.

\Cref{tab:bench} is the reference table. The machine has $20$ hardware threads, the code is built with optimization, the compiler is rustc 1.100.1, and the system is Windows 11; the cold replay is sequential, and the thread count plays no role.

\begin{table}[t]
\centering\small
\begin{tabular*}{\textwidth}{@{}l @{\extracolsep{\fill}} r r r r r@{}}\toprule
Family & Size & P50 ($\mu$s) & P95 ($\mu$s) & Peak nodes & Decl.\\\midrule
shared & 256 & 571 & 700 & 522 & 257\\
shared & 512 & 1{,}252 & 1{,}412 & 1{,}034 & 513\\
shared & 1024 & 2{,}372 & 2{,}795 & 2{,}058 & 1{,}025\\
\addlinespace
paths & 256 & 889 & 1{,}079 & 4 & 256\\
paths & 512 & 1{,}687 & 2{,}091 & 4 & 512\\
paths & 1024 & 3{,}535 & 3{,}832 & 4 & 1{,}024\\
\addlinespace
comps & 256 & 1{,}137 & 1{,}223 & 8 & 256\\
comps & 512 & 2{,}274 & 2{,}620 & 8 & 512\\
comps & 1024 & 4{,}341 & 4{,}984 & 8 & 1{,}024\\
\addlinespace
independent & 256 & 545 & 629 & 12 & 257\\
independent & 512 & 1{,}054 & 1{,}301 & 12 & 513\\
independent & 1024 & 2{,}055 & 2{,}377 & 12 & 1{,}025\\
\bottomrule\end{tabular*}

\caption{The benchmark reference table: median and 95th-percentile time of a cold replay in microseconds, arena nodes at the end, and declarations.}\label{tab:bench}
\end{table}

Within each family the time grows roughly in proportion to the size; for the shared family it is $\factBenchShared$ microseconds at $1024$ declarations. The node counts of the path and composition families are small because their declarations share all structure by interning.

\subsection{A regression that the tests did not see}\label{sec:regression}
In the final series of measurements the criterion was met in only $\factMemoRoundsPass$ of $\factMemoRounds$ rounds, and the cells that exceeded it changed from round to round, though the families \emph{shared} and \emph{independent} were always high. One run on a busy machine cannot separate noise from regression, so we compared the kernel with a build of the kernel at the earlier rule set on which the reference table had been taken, running the two binaries in alternation in the same session and taking the first-round table of each. The generators are the same except for \emph{comps}, whose earlier form violated a side condition of \Cref{sec:gl4} and was rewritten, so that family is shown only for reference. In $\factAbRounds$ alternating rounds the earlier build met the criterion in $\factAbOldPass$ and the present one in $\factAbNewPass$, so the effect was real, and in a single run it was masked by noise of the same size.

The suspect was the memoization of \Cref{sec:impl}. The two tables used the default hasher of the standard library, which is chosen to resist adversarial keys, and they were consulted, filled and had a reference count incremented even for values that are read back in one step; these are small declarations, exactly where the two families sit. The change was a multiplicative hasher and a bypass for constants, $\factMemoLines$ lines in the kernel, with a test that the constants do not enter the table and that a set of $4096\cdot 8 \cdot 4$ keys hash apart. The outputs of all example libraries are byte-identical with and without it. With the change the criterion was met in the first round in $\factMemoAfterRounds$ of $\factMemoAfterRounds$ consecutive rounds against the \emph{unchanged} reference table, and in an alternating comparison of $\factMemoAbRounds$ rounds ($\factMemoAbRuns$ runs) every run met it. The medians of the present kernel differ from those of the earlier build by between $-\factMemoDeltaMin\%$ and $+\factMemoDeltaMax\%$ on the families \emph{shared}, \emph{paths} and \emph{independent}. The remaining difference of a few percent is most likely due to three changes made after the earlier build: the side conditions of composition, the tope context, and the dispatch for higher inductive types. We have not separated their effects, and the difference lies well inside the criterion.

\paragraph*{State of the machine.} Runs that followed immediately the full test suite in optimized mode were $\factIdleLow$ to $\factIdleHigh$ percent higher in every family, with one far outlier, and failed the criterion; the same code on an idle machine met it in the first round. The numbers of this section were taken on an idle machine, and a repetition of the benchmark should be made under the same condition. The criterion detects regressions on one machine; the table makes no statement about the speed of the kernel relative to any other system.

\section{Limitations and related work}\label{sec:limits}

\subsection{The limits of the system}
The following limits apply to the system described here, in order of importance.
\begin{enumerate}[label=(\arabic*),leftmargin=2.2em,itemsep=2pt]
\item \emph{The meta-theory is not mechanized.} The argument that the three regimes combine soundly is an argument from published models, the cubical-set model for composition, $\Glue$ and universes~\cite{CCHM,OP}, the simplicial model for the directed regime~\cite{RS}, and their product along the constant embedding. The shape layer, the tope context of \rn{Tope-Or}, the restricted pattern of higher inductive types and the kernel's treatment of faces are our formulations; for none of them do we have a proof of soundness.
\item \emph{Definitional $\uabeta$ is a kernel rule justified by argument} (\Cref{sec:uabeta}). It depends on a regularity equation that is not a consequence of the cubical rules for an abstract base, it is used by four of the example libraries, and no external system confirms it.
\item \emph{Transport along a composition in the universe with several walls may be undecided.} The merged equivalence is a pending value and the transport does not compute (\Cref{sec:cases}).
\item \emph{Higher inductive types} are a restricted instance of the pattern of~\cite{CHM}: constructors whose boundary contains a composition, and indexed higher inductive types, are not covered.
\item \emph{Directed univalence} for a universe of directed types is a non-goal, and mixed faces, such as a cubical path indexed by a directed variable, are not supported (\Cref{sec:regimes}).
\item \emph{Conditional statements.} In the dimension layer, the non-invertibility of the arrows of $\Two$ and the non-discreteness of $\Two$ rest on a disclosed axiom; \factExamplesWithAxioms{} of the \factExamples{} example libraries declare at least one opaque declaration, and the six case-study libraries declare none.
\item \emph{External checks are partial.} Segal associativity was not reproduced in Rzk (\Cref{sec:cross}).
\item \emph{Platform.} The kernel has been run on Windows on x86-64 only. For a Linux target we have compiled and linted the whole workspace, and checked that all example libraries produce byte-identical output after their line endings are converted; we have not run the kernel on Linux, and the GPU backend has only been run on one GPU.
\item \emph{Incompleteness.} Where no rule covers a case the kernel answers \emph{inconclusive}. Soundness is preserved at the price of completeness, and a true judgement may be left undecided.
\item \emph{Search.} The tactic engine is first-order, and the accelerators have not shortened any search that we have run (\Cref{sec:search}).
\end{enumerate}
No mathematical discovery is claimed. The kernel and its libraries mechanize statements that are already known. The title names the intended application of the system, and no result of this paper comes from that application.

\subsection{Related work}
\emph{Cubical type theories.} Cubical type theory with De Morgan interval, composition and $\Glue$ is due to Cohen, Coquand, Huber and M\"ortberg~\cite{CCHM}; Orton and Pitts axiomatize the models in a topos~\cite{OP}; Coquand, Huber and M\"ortberg add higher inductive types~\cite{CHM}. Cubical Agda~\cite{VMA} is the principal implementation, as an extension of a large proof assistant; its type checker is part of a larger system. Our kernel is a separate, smaller component, and it implements the directed regime as well; it is also much less complete, and we have not attempted the surface of Cubical Agda.

\emph{Directed and simplicial type theory.} Riehl and Shulman~\cite{RS} introduce a type theory with shapes, topes and extension types for synthetic $(\infty,1)$-category theory, implemented in the proof checker Rzk~\cite{KRW}. Our directed regime is that theory, with the order structure on $\Two$ treated as a decidable fragment, and with the shape layer as a variant in which shapes are types. Kudasov, Riehl and Weinberger formalize the Yoneda lemma in Rzk; our category library contains a version of it for a Segal-category skeleton, which is less general than theirs.

\emph{Two levels.} Two-level type theory separates an outer strict level from fibrant types~\cite{ACKS}. Our separation discipline differs from it. It separates the regimes of interval variables and obtains the two-level picture as a consequence, and its soundness is argued and not proved.

\emph{Kernels and implementation.} Small trusted kernels in the LCF tradition~\cite{LCF}, normalization by evaluation~\cite{BS}, hash-consing~\cite{FC} and the kernel of Lean~\cite{LEAN} are the background of our implementation. The kernel of Lean is a kernel for a theory with an inductive identity type, without Kan composition or a directed regime. We make no comparison of its size or its speed with ours. The automation of boundary filling in cubical type theories is the work of Dor\'e, Cavallo and M\"ortberg~\cite{DCM}, on which our tactic \texttt{kan} is modelled in a much smaller form.

\emph{Intended statements.} The statements for which a kernel with native higher-categorical structure is intended belong to higher category theory and derived geometry~\cite{HTT} and to homotopy type theory~\cite{HOTT}. Beyond the libraries of \Cref{sec:cases}, none of them is attempted here.

\section{Conclusion}\label{sec:concl}

We have described a verification-first kernel for native higher geometry. Three theories are decided by one trusted part, with the strict fragment as their common base, and a rule of that part makes transport along $\ua$ compute. The implementation keeps that part small: an interned arena, typed spines and a face lattice in machine words, with a budget on every resource. Its trusted part has \factTcbLines{} lines and decides the judgements of three regimes; univalence and higher inductive types are checked by it, and a layer of search and acceleration outside it submits every output to the kernel for rechecking. The evidence consists of a catalogue of \factRules{} rules, tests designed to fail, an analysis of a defect in the side conditions of composition, a comparison with two external systems, and a benchmark with its protocol, together with a performance regression that the protocol exposed and the change that removed it.

The limits carry as much weight as these results. The meta-theory is not mechanized. Definitional $\uabeta$ is a kernel rule justified by an argument and not checked by any external system. A transport along a composition with several walls may remain undecided, and the evidence for the platform comes from one operating system. The system is a product and a kernel, and no mathematical discovery is claimed.

\appendix
\section{Catalogue of the cited rules}\label{app:rules}

The kernel decides every judgement by a fixed catalogue of rules (\Cref{tab:rules}). Each rule that the text cites has a name, set in small capitals, and every occurrence of the name in the text links to its row here. \Cref{tab:rulesa,tab:rulesb} give the rules in the order of the paper's argument, grouped by the part of the calculus that they concern, with a statement and the sections in which they are used. The statements are abbreviated; the complete catalogue records for every rule the function that implements it and the tests that exercise it, and it is distributed with the system.

\begin{table}[ht]
\centering\footnotesize
\begin{tabularx}{\textwidth}{@{}r l >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}p{17mm}@{}}\toprule
No. & Rule & Statement & Section\\\midrule
\multicolumn{4}{@{}l}{\emph{Packages and scoping}}\\
1 & \hypertarget{rn:Pkg-Decode}{\textsc{Pkg-Decode}} & a malformed package is rejected as an invalid encoding, before any term is evaluated & \labelcref{sec:impl}\\
2 & \hypertarget{rn:Pkg-Order}{\textsc{Pkg-Order}} & a child index is smaller than the index of its node & \labelcref{sec:impl}\\
3 & \hypertarget{rn:Scope-Index}{\textsc{Scope-Index}} & bound variables are indices; ordinary and dimension indices are separate & \labelcref{sec:impl}\\
4 & \hypertarget{rn:Separation}{\textsc{Separation}} & a context binds interval variables of at most one regime & \labelcref{sec:calculus}\\
\midrule
\multicolumn{4}{@{}l}{\emph{Typing}}\\
5 & \hypertarget{rn:Path-App}{\textsc{Path-App}} & a path applied to a dimension term has the type of its family at that term & \labelcref{sec:calculus}\\
6 & \hypertarget{rn:Path-Ends}{\textsc{Path-Ends}} & the body of a path abstraction restricts to the declared endpoints & \labelcref{sec:calculus,sec:trust}\\
7 & \hypertarget{rn:Hom-Ends}{\textsc{Hom-Ends}} & the body of an arrow abstraction has the declared endpoints & \labelcref{sec:trust}\\
8 & \hypertarget{rn:Comp-Face}{\textsc{Comp-Face}} & the face of a wall does not depend on the composition dimension & \labelcref{sec:calculus,sec:trust}\\
9 & \hypertarget{rn:Comp-Base}{\textsc{Comp-Base}} & on every branch of a wall face, the wall at $0$ is convertible to the base & \labelcref{sec:calculus,sec:trust}\\
10 & \hypertarget{rn:Comp-Overlap}{\textsc{Comp-Overlap}} & walls agree where their faces overlap & \labelcref{sec:calculus,sec:trust}\\
11 & \hypertarget{rn:Glue-Equiv}{\textsc{Glue-Equiv}} & an equivalence is a map with a proof that it is one, a record with a quasi-inverse, or a strict isomorphism & \labelcref{sec:calculus}\\
12 & \hypertarget{rn:Glue-Side}{\textsc{Glue-Side}} & the side condition of $\glue$ is checked on its face only & \labelcref{sec:calculus}\\
13 & \hypertarget{rn:Transp}{\textsc{Transp}} & transport in a family of higher inductive types is a transport followed by a homogeneous composition & \labelcref{sec:calculus}\\
\midrule
\multicolumn{4}{@{}l}{\emph{Conversion}}\\
14 & \hypertarget{rn:Conv-Handle}{\textsc{Conv-Handle}} & identical handles are convertible & \labelcref{sec:impl}\\
15 & \hypertarget{rn:Conv-Hash}{\textsc{Conv-Hash}} & a difference in hash or in structure is never evidence of inequality & \labelcref{sec:design,sec:impl,sec:trust}\\
16 & \hypertarget{rn:Conv-Pi}{\textsc{Conv-Pi}} & at a $\Pi$-type, terms are compared after application to a fresh variable & \labelcref{sec:trust}\\
17 & \hypertarget{rn:Conv-Proof}{\textsc{Conv-Proof}} & any two proofs of $s \le t$ are convertible & \labelcref{sec:calculus}\\
18 & \hypertarget{rn:Conv-Face}{\textsc{Conv-Face}} & conversion under a face is checked branch by branch & \labelcref{sec:calculus}\\
19 & \hypertarget{rn:Conv-Split}{\textsc{Conv-Split}} & conversion through a face split is checked branchwise & \labelcref{sec:cases}\\
20 & \hypertarget{rn:Neutral-Type}{\textsc{Neutral-Type}} & a neutral term records its type, and the endpoints of a neutral path follow from it & \labelcref{sec:calculus,sec:impl}\\
21 & \hypertarget{rn:Neutral-Comp}{\textsc{Neutral-Comp}} & a composition in a neutral family is the head of a neutral value & \labelcref{sec:calculus,sec:impl}\\
22 & \hypertarget{rn:Comp-Discrete}{\textsc{Comp-Discrete}} & in a set, a composite whose active walls all end at the base is the base & \labelcref{sec:calculus}\\
23 & \hypertarget{rn:Comp-Restrict}{\textsc{Comp-Restrict}} & a restricted pending composition is evaluated again & \labelcref{sec:calculus,sec:trust}\\
\midrule
\multicolumn{4}{@{}l}{\emph{Glue and the universe}}\\
24 & \hypertarget{rn:Glue-Comp}{\textsc{Glue-Comp}} & composition in a $\Glue$ family by the five steps & \labelcref{sec:calculus}\\
25 & \hypertarget{rn:Fibre-Path}{\textsc{Fibre-Path}} & the fibre path and $\pathToEquiv$ are constructed at the meta level and then checked & \labelcref{sec:calculus}\\
26 & \hypertarget{rn:Univ-Comp}{\textsc{Univ-Comp}} & composition in the universe with one wall is a $\Glue$ type & \labelcref{sec:calculus}\\
27 & \hypertarget{rn:Split-Merge}{\textsc{Split-Merge}} & walls are split on their faces and merged into one $\Glue$ & \labelcref{sec:calculus}\\
\bottomrule\end{tabularx}

\caption{Rules of the kernel cited in the text: packages, typing, conversion, and composition in $\Glue$ and the universe.}\label{tab:rulesa}
\end{table}

\begin{table}[ht]
\centering\footnotesize
\begin{tabularx}{\textwidth}{@{}r l >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}p{17mm}@{}}\toprule
No. & Rule & Statement & Section\\\midrule
\multicolumn{4}{@{}l}{\emph{Faces and order}}\\
28 & \hypertarget{rn:Dim-Meet}{\textsc{Dim-Meet}} & $i \wedge \neg i$ is not $0$ & \labelcref{sec:calculus}\\
29 & \hypertarget{rn:Face-Join}{\textsc{Face-Join}} & disjunction keeps the more general of two branches & \labelcref{sec:calculus}\\
30 & \hypertarget{rn:Face-Forall}{\textsc{Face-Forall}} & universal quantification drops the branches that constrain the variable & \labelcref{sec:calculus,sec:impl}\\
31 & \hypertarget{rn:Face-Imp}{\textsc{Face-Imp}} & implication holds when every branch is covered by a branch of the consequent & \labelcref{sec:calculus,sec:impl}\\
32 & \hypertarget{rn:Face-Canon}{\textsc{Face-Canon}} & a face is its canonical set of branches, whatever the width of the context & \labelcref{sec:calculus,sec:cases}\\
33 & \hypertarget{rn:Order}{\textsc{Order}} & satisfiability and implication of topes by closure under reflexivity, transitivity and $0 \le x \le 1$ & \labelcref{sec:calculus}\\
34 & \hypertarget{rn:Order-Width}{\textsc{Order-Width}} & a branch has at most $62$ free coordinates & \labelcref{sec:calculus,sec:impl}\\
\midrule
\multicolumn{4}{@{}l}{\emph{Extension types, shapes and inductive types}}\\
35 & \hypertarget{rn:Hom-Ext}{\textsc{Hom-Ext}} & the arrow type is an extension type & \labelcref{sec:calculus}\\
36 & \hypertarget{rn:Ext}{\textsc{Ext}} & formation, introduction, elimination, $\eta$ and boundary of extension types & \labelcref{sec:calculus}\\
37 & \hypertarget{rn:Tope-Wf}{\textsc{Tope-Wf}} & topes are positive formulas of bounded arity & \labelcref{sec:calculus}\\
38 & \hypertarget{rn:Tope-Or}{\textsc{Tope-Or}} & disjunction elimination needs the disjunction in the current tope context & \labelcref{sec:calculus,sec:limits}\\
39 & \hypertarget{rn:Shape}{\textsc{Shape}} & shapes are types, and their elements are functions & \labelcref{sec:calculus}\\
40 & \hypertarget{rn:Shape-Or}{\textsc{Shape-Or}} & disjunction elimination and pointwise composition for shape types & \labelcref{sec:calculus}\\
41 & \hypertarget{rn:Hit-Bdry}{\textsc{Hit-Bdry}} & constructor boundaries are the whole boundary of the cube, in the schema, and compatible & \labelcref{sec:calculus,sec:impl}\\
42 & \hypertarget{rn:Hit-Pos}{\textsc{Hit-Pos}} & a higher inductive type occurs strictly positively & \labelcref{sec:calculus,sec:impl}\\
43 & \hypertarget{rn:Hit-Elim}{\textsc{Hit-Elim}} & dependent elimination computes on constructors and on formal composition & \labelcref{sec:calculus}\\
\midrule
\multicolumn{4}{@{}l}{\emph{Resources}}\\
44 & \hypertarget{rn:Budget}{\textsc{Budget}} & every resource has a limit; exhaustion gives the answer undecided and leaves the snapshot unchanged & \labelcref{sec:impl}\\
45 & \hypertarget{rn:Memo-Hash}{\textsc{Memo-Hash}} & restriction and read-back are memoized, with a bounded table and a multiplicative hasher; the result is unchanged & \labelcref{sec:impl}\\
46 & \hypertarget{rn:Readback}{\textsc{Readback}} & read-back of a normal form is budgeted; past the budget the normal form is folded & \labelcref{sec:impl}\\
\bottomrule\end{tabularx}

\caption{Rules of the kernel cited in the text: faces and order, extension types, shapes and inductive types, and resources.}\label{tab:rulesb}
\end{table}

\section{The package format}\label{app:format}

A package is little-endian throughout. The header has $16$ bytes: the magic \code{HYTT} (4 bytes), the format version (2 bytes, equal to $\factFormatVersion$), the rule-set version (2 bytes, supported values only), the number of nodes (4 bytes) and the number of declarations (4 bytes), in this order. A node is a tag byte followed by the fields of its tag, each a 32-bit word. A child index must be smaller than the index of its node, and a root must be smaller than the number of nodes. The tags are numbered $0$ to $\factTagMax$ in groups: tags $0$ to $18$ for the common core (universes, $\Bool$, $\N$, variables, global references, $\Pi$, $\Sigma$, their eliminations and annotation); $19$ to $27$ for dimension terms and paths; $28$ to $33$ for face formulas; $34$ to $36$ for composition and its walls; $37$ to $39$ for $\Glue$; $40$ to $50$ for the type $\Two$, order, the empty type and arrows; and the remaining tags for extension types, topes, disjunction elimination, higher inductive types and the shape layer. A declaration is a name (a length and UTF-8 bytes), a type root and a body root; the body root $\texttt{0xFFFFFFFF}$ marks an opaque declaration. A package with a byte after the last declaration is rejected.

\section{Artifacts and reproduction}\label{app:artifacts}

\paragraph{Reproduction.} The system is distributed as a source tree with no dependencies for the kernel. The results of the paper are reproduced by the following commands, each of which must succeed: the tests of the workspace, the replay of the libraries from the empty snapshot, the benchmark against its reference table, and the dependency tree of the kernel crate, which lists no dependency.
\begin{itemize}[leftmargin=2.2em,itemsep=0pt,topsep=3pt]
\item \code{cargo test --offline}
\item \code{hyperion check examples/\textit{library}.ht}
\item \code{hyperion-bench bench/baseline.tsv}
\item \code{cargo tree -p hyperion-kernel}
\end{itemize}

\paragraph{Libraries.} The libraries of \Cref{tab:cases} are the following files of the \code{examples} directory; \code{hyperion check} replays a file from the empty snapshot.
\begin{itemize}[leftmargin=2.2em,itemsep=0pt,topsep=3pt]
\item \code{ua-two-sided.ht}, \code{univalence.ht}, \code{propext.ht}
\item \code{hits.ht}, \code{text-directed.ht}, \code{universe-composition.ht}
\end{itemize}

\paragraph{Cross-check material.} The tools were the following.
\begin{itemize}[leftmargin=2.2em,itemsep=0pt,topsep=3pt]
\item Cubical Agda 2.8.0, build 3d04bac, with the cubical library 0.9; SHA-256 prefix of the executable:
\code{b16a66137a4c9870e3df}.
\item Rzk 0.11.4; SHA-256 prefix of the executable: \code{feef0f7560bf0a871a9b}.
\end{itemize}
The Agda file \code{Crosscheck.agda} holds the positive statements, and the files \code{NegWall}, \code{NegOverlap}, \code{NegBase} and \code{OpenUaBeta} hold the rejected ones. The probes for the kernel are the \code{.ht} files beside them, and the Rzk files are \code{Directed.rzk} and \code{Reverse.rzk} with their kernel counterparts. Library flags were \code{--safe --cubical --guardedness}. The statements of \Cref{tab:cross} are the contents of these files and nothing else.

\paragraph{Dependence of the libraries on the $\uabeta$ rule.} The experiment of \Cref{sec:uabeta} was run on a copy of the kernel in which the rule can be switched off by an environment variable; the distributed kernel is unchanged. Four of the $\factExamples$ example libraries fail with the rule off, and the first failing rule is \rn{Path-Ends}. The experiment names the first failing declaration of each.

\paragraph{Platform record.} The workspace was built and tested on Windows on x86-64 with rustc 1.100.1. The Linux check consisted of the compilation and linting of the workspace for the target \code{x86\_64-unknown-linux-gnu}, with no linking and no execution, and of a comparison of the outputs of the example libraries after conversion of line endings.

\end{document}